\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Property-Preserving Sparsification by First-Order Transductions Fails at Half-Graph Height Three},pdfauthor={Qian Peng and Peiwei Wu}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{Property-Preserving Sparsification by First-Order Transductions Fails at Half-Graph Height Three}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle
\vspace{-1.75em}

\begin{abstract}
We construct a monadically stable class of graphs of semi-induced half-graph height three with no weakly sparse representative under first-order transduction equivalence. The threshold is sharp. Every class of simple graphs of height at most two is equivalent without copying to a class excluding $K_{4,4}$ as a subgraph.

Our graphs are the shadows of a computable sequence of hypergraphs whose incidence graphs form a nowhere dense class. For any $b\ge1$ and any fixed pair of transductions, even with copying, only finitely many terms are recoverable from the entire sequence through $K_{b,b}$-free intermediate graphs. Taking transducibility from the sequence as the property refutes the conjecture of M\"ahlmann and Siebertz. The hereditary closure also has no weakly sparse representative. The shadows exclude semi-induced co-matchings of order three, so adding all loops refutes the existential positive refinement.

When source and target have the same order, we omit blocks with interchangeable branches because a short path through such a block between the origins of an intermediate edge would force a forbidden biclique. For each sufficiently late target of order $n$, the prescribed girths allow a forest encoding with at most $n!\,2^{O(n)}$ labeled outputs on $[n]$ from all later terms combined.
\end{abstract}

\section{Introduction}\label{sec:intro}

Can we recover a sparse representation from the graph it defines?
In Figure~\ref{fig:blocks} each square represents a block, and joining
distinct points in a common block gives the \emph{shadow}. The ends of
\(01\) and their common neighbors recover \(e_0\), as do those of \(23\).
Whenever the incidence girth exceeds six, a first-order formula tells us
when two edges name the same block. A transduction cannot take the
equivalence classes of such names as new vertices.

\begin{figure}[!htbp]
\setlength{\abovecaptionskip}{6pt}
\centering
\setlength{\unitlength}{1pt}
\newcommand{\pointnode}[3]{\put(#1,#2){\circle{10}}\put(#1,#2){\makebox(0,0){\scriptsize #3}}}
\newcommand{\blocknode}[2]{\put(#1,#2){\makebox(0,0){\rule[-3pt]{6pt}{6pt}}}}
\newcommand{\diamondedges}[1]{%
  \put(#1,40){\begin{picture}(0,0)
    \put(-21,4){\line(3,4){18}}\put(3,28){\line(3,-4){18}}
    \put(-21,-4){\line(3,-4){18}}\put(3,-28){\line(3,4){18}}
    \put(-19,0){\line(1,0){38}}\put(0,-27){\line(0,1){54}}
  \end{picture}}}
\begin{picture}(383,94)
  \put(30,40){\line(-3,4){15}}\put(30,40){\line(-3,-4){15}}
  \put(30,40){\line(-1,0){15}}\put(30,40){\line(1,0){25}}
  \put(100,40){\line(-1,0){35}}\put(100,40){\line(1,0){35}}
  \put(100,40){\line(0,1){27}}\put(100,40){\line(0,-1){27}}
  \put(170,40){\line(3,4){15}}\put(170,40){\line(3,-4){15}}
  \put(170,40){\line(1,0){15}}\put(170,40){\line(-1,0){25}}
  \blocknode{30}{40}\blocknode{100}{40}\blocknode{170}{40}
  \put(33,53){\makebox(0,0){\(e_1\)}}\put(113,53){\makebox(0,0){\(e_0\)}}
  \put(167,53){\makebox(0,0){\(e_2\)}}
  \pointnode{60}{40}{0}\pointnode{140}{40}{1}
  \pointnode{100}{72}{2}\pointnode{100}{8}{3}
  \pointnode{12}{64}{4}\pointnode{10}{40}{5}\pointnode{12}{16}{6}
  \pointnode{188}{64}{7}\pointnode{190}{40}{8}\pointnode{188}{16}{9}
  \diamondedges{253}\diamondedges{301}\diamondedges{349}
  \put(253,88){\makebox(0,0){\(e_1\)}}\put(301,88){\makebox(0,0){\(e_0\)}}
  \put(349,88){\makebox(0,0){\(e_2\)}}
  \pointnode{277}{40}{0}\pointnode{325}{40}{1}
  \pointnode{301}{72}{2}\pointnode{301}{8}{3}
  \pointnode{253}{72}{4}\pointnode{229}{40}{5}\pointnode{253}{8}{6}
  \pointnode{349}{72}{7}\pointnode{373}{40}{8}\pointnode{349}{8}{9}
\end{picture}
\caption{Incidence tree and shadow of \(e_0=\{0,1,2,3\}\), \(e_1=\{0,4,5,6\}\), \(e_2=\{1,7,8,9\}\).}
\label{fig:blocks}
\end{figure}

Every output vertex must come from a single input vertex. A shadow of
\(m\) blocks on \(n\) points offers a \(k\)-copy transduction at most
\(kn\) vertex slots, whereas its incidence graph needs \(n+m\). Even
when \(n+m>kn\), this rules out only the most direct inverse; another
sparse encoding or a larger shadow might still suffice. We construct a
class in which neither possibility works.

\subsection{Property preservation and equivalence}\label{sec:reduction}

Graphs are finite, undirected and simple unless specified otherwise. Classes and transduction
outputs are taken up to isomorphism. On disjoint lists \(a_1,\ldots,a_s\) and
\(b_1,\ldots,b_s\) of distinct vertices, a \emph{biclique} requires all cross edges, a
\emph{half-graph} requires exactly the cross edges \(a_i b_j\) with \(i\le j\), and a
\emph{co-matching} requires exactly those with \(i\ne j\). We call these patterns of order
\(s\) \emph{semi-induced} because edges within a list are unrestricted. The height of a graph
is the largest order of a semi-induced half-graph in it, or zero if there is none. Let
\(\mathcal B_b\) be the class of graphs excluding the biclique of order \(b\). A class is
\emph{weakly sparse} if it is contained in some \(\mathcal B_b\).

A first-order (FO) transduction may mark vertices by finitely many arbitrary unary
predicates, define adjacency by fixed formulas and select an induced subgraph.
We allow any fixed positive copying factor. For such a rule \(T\), the class
\(T(\mathcal A)\) consists of all outputs on inputs from \(\mathcal A\), over all
permitted choices. We write \(\mathcal E\preceq\mathcal A\) if
\(\mathcal E\subseteq T(\mathcal A)\) for a single \(T\). Mutual transducibility
is \emph{transduction equivalence}. A property of classes is
\emph{transduction-closed} if it passes from \(\mathcal A\) to every
\(\mathcal E\preceq\mathcal A\).

M\"ahlmann and Siebertz ask whether, for every nontrivial transduction-closed property
\(\mathcal P\) and every graph class \(\mathcal A\), the following conditions are equivalent
(\cite[Conjecture~3]{MSlics}, numbered 1.3 in~\cite{MSpre}).
\begin{enumerate}
\item \(\mathcal A\) has property \(\mathcal P\) and bounded height.
\item There is a weakly sparse class \(\mathcal D\) with property \(\mathcal P\) such that
\(\mathcal A\preceq\mathcal D\).
\end{enumerate}
We disprove the implication from~1 to~2 even for a \emph{monadically stable}
class, that is, one from which no FO transduction produces all half-graphs.

To see why the question calls for a reverse transduction, let \(\mathcal C_0\)
be a monadically stable class. Following~\cite{BNOS}, we consider the
\emph{principal property} of being transducible from \(\mathcal C_0\),
\begin{equation}\label{eq:property}
    \mathcal P_{\mathcal C_0}(\mathcal E)
    \quad\Longleftrightarrow\quad \mathcal E\preceq\mathcal C_0.
\end{equation}
Composition and passage to subclasses make this property transduction-closed.
It is nontrivial because the identity witnesses it for \(\mathcal C_0\),
whereas monadic stability rules it out for the class of all graphs.
Thus for \(\mathcal A=\mathcal C_0\), condition~2 asks for a weakly sparse
\(\mathcal D\) with \(\mathcal C_0\preceq\mathcal D\preceq\mathcal C_0\).
In other words, we need rules \(S,U\) and an integer \(b\ge1\) with
\[
    \mathcal D\subseteq S(\mathcal C_0)\cap\mathcal B_b,
    \qquad \mathcal C_0\subseteq U(\mathcal D).
\]
For fixed \(S,b\) the intersection itself is the largest admissible host.

One direction is known in full generality for monadically stable
classes. Each can be obtained by an FO transduction from a nowhere
dense class~\cite[Theorem~1]{PW}. For our shadows the incidence graphs
already serve this purpose.

The reverse direction is known under an extra hypothesis. Suppose a
monadically stable class has \emph{inherently linear neighborhood
complexity}, meaning that every fixed transduction image has linear
neighborhood complexity. Dreier, Gajarsk\'y and
Pilipczuk~\cite[Theorem~1]{reversal} then obtain a class of bounded
expansion transducible from the given class, an \(O(n^4)\)-time encoding
and a fixed FO interpretation back. The density bound on subgraphs
implies weak sparsity, so this host satisfies both requirements.

We show that even a height bound of three cannot replace the extra
hypothesis. The difficulty is that a target \(G\) may be recovered from
a host obtained from some \emph{other} graph \(H\). Thus failure of
coverage requires
\[
  \forall S,U\;\forall b\ge1\;\exists G\in\mathcal C_0\;\forall H\in\mathcal C_0
  \qquad G\notin U\bigl(S(\{H\})\cap\mathcal B_b\bigr).
\]
In our sequence, once \(S,U,b\) are fixed, every sufficiently late target
is missed by every source.

\begin{theorem}\label{thm:main}
There is a computable sequence \(G_1,G_2,\ldots\) of strictly increasing orders
whose class \(\mathcal C_0\) has the following properties.
\begin{enumerate}
\item For every fixed FO transduction \(T\), the height in \(T(\mathcal C_0)\) is bounded by a
constant depending only on \(T\).
\item Every graph in \(\mathcal C_0\) has height exactly three and excludes the co-matching of
order three.
\item For every pair of FO transductions \(S,U\) with arbitrary respective fixed positive
copying factors \(k,\ell\), and every integer \(b\ge1\), the intersection of
\(\mathcal C_0\) with \(U(S(\mathcal C_0)\cap\mathcal B_b)\) is finite. In particular,
\begin{equation}\label{eq:miss}
    \mathcal C_0\ \nsubseteq\ U\bigl(S(\mathcal C_0)\cap\mathcal B_b\bigr).
\end{equation}
\end{enumerate}
The hereditary closure satisfies the same height and co-matching bounds from above
and the analogue of \eqref{eq:miss}.
Both classes admit a one-way FO transduction from a nowhere dense sequence of incidence graphs
of girth tending to infinity. The separation holds even if intermediate graphs may have loops.
\end{theorem}

At height two the reverse transduction can be made quite explicit.
After we retain one representative of each twin class, every component
containing \(K_{4,4}\) is a clique or a complete bipartite graph with at
most a matching deleted in either case. A star can identify the component,
leaving only the missing pairs to record. This gives a copying-free
equivalence with a subclass of \(\mathcal B_4\) for every class of simple
graphs of height at most two (Section~\ref{sec:height}, Theorem~\ref{thm:two}).

For infinite subsequences, transducibility corresponds exactly to inclusion
of their index sets modulo finite sets (Corollary~\ref{cor:subsequences}).
The finite intersection in Theorem~\ref{thm:main}, however, cannot extend to
the hereditary closure. In the sequence constructed below the maximum degree
of an \(n\)-vertex shadow is at most \((d-1)\log_2 n\le(\log_2 n)^2\), where
\(d\) is its block size. Greedy independent sets have size at least
\(n/(1+(\log_2 n)^2)\). Thus the closure contains arbitrarily large edgeless
graphs, recoverable by the identity through edgeless intermediates.

Under the convention of Braunfeld, Ne\v{s}et\v{r}il, Ossona de Mendez and
Siebertz~\cite{BNOS} that every class contains the empty graph, the hereditary
closure answers their question about weakly sparse representatives negatively
(Proposition~21.15(2), numbered 81(2) in HTML). The equivalence they prove
remains valid. The bounded-expansion qualification in their preceding conjecture
is a separate issue. Our choice of property settles the universal question without altering
the positive cases already established for bounded shrub-depth, linear
clique-width, clique-width, twin-width, and merge-width
(see~\cite[Theorems~4 and~10]{MSlics} for those individual width
classes).

\subsection{Reflexive graphs}

The exclusion of co-matchings has a further consequence for existential
positive (EP) transductions, whose formulas use only existential quantification,
conjunction and disjunction over atoms. A class excluding both arbitrarily
large half-graphs and arbitrarily large co-matchings is called
\emph{semi-ladder-free} in~\cite{MSlics}.

\begin{corollary}\label{cor:ep}
The implication from (1) to (2) in \cite[Conjecture~1.7]{MSpre} and
\cite[Conjecture~7]{MSlics} fails. There is a semi-ladder-free class of reflexive
graphs with a nontrivial FO-transduction-closed property that admits no EP
transduction from a weakly sparse reflexive class with that property.
\end{corollary}

\begin{proof}
Adding all loops to the hereditary closure leaves the cross edges on disjoint
lists unchanged. The resulting reflexive class is therefore semi-ladder-free.
In the universe allowing loops it has property~\eqref{eq:property}, since
induced selection and addition of loops are FO operations. An EP decoder from
a weakly sparse host with that property, followed by FO deletion of loops,
would recover the hereditary closure and hence violate~\eqref{eq:miss}.

For the one-way representation we add all loops to the incidence graphs,
mark the blocks by \(B\) and select the desired points by a separate mark.
On these points the EP edge formula is
\[
  E(x,y)\ \lor\ \exists z\,\bigl(B(z)\land E(x,z)\land E(y,z)\bigr).
\]
The first disjunct supplies precisely the diagonal. Since adding loops leaves
shallow clique minors unchanged, the reflexive incidence graphs still form a
nowhere dense class, as required for the one-way conclusion of
\cite[Conjecture~6]{MSlics} on this example.
\end{proof}

\subsection{Counting reconstructions}

Suppose we are choosing the next shadow on \(n\) points against two fixed
rules. Once \(n\) exceeds the order of every earlier term multiplied by
both copying factors, only the two possibilities in the opening example
remain. The rules might encode a shadow of order \(n\) in some unexpected
way, or they might start from a larger shadow.

At the current order we count how many bits are needed to describe the
intermediate graph. Large incidence girth makes the ball around a block
a tree. If its marked branches agree up to a suitable quantifier rank,
a single intermediate edge whose origins are joined by a short path
through the block would force a forbidden biclique. To omit a block we
must also account for what the formulas can detect after it disappears.
A pair whose short path used the block can safely be treated as far
apart, provided there are enough repetitions of the branch types at
each point of the block. A surviving path, on the other hand, may lose
a branch that mattered to the formula. We retain the original branch
types along the path (Sections~\ref{sec:erase} and~\ref{sec:decode}).

For later sources even a good estimate for each graph separately would leave
an infinite sum. Instead we prescribe their incidence girths in terms of the
present target order. The relevant balls around the at most \(n\) origins of
the output then form a forest. Its branches may be arbitrarily large, but the
paths joining nearby origins have total length \(O(n)\) in a spanning forest.
Finite types describe the remaining branches. To account for witnesses even
outside these balls we also retain the truth values of finitely many sentences
on the whole marked graph. With one permutation for the labels this gives
at most \(n!\,2^{O(n)}\) outputs over all later sources together
(Section~\ref{sec:forest}).

Both counts include one permutation of the output labels. With the block
size \(d\) fixed, each omitted block saves about \((d-1)\log_2 n\) bits,
so \(n\) omissions suffice to pay for this permutation. We choose the
sampling density high enough to guarantee that many omissions for
\emph{every} marking, even after breaking all short cycles. The surviving
shadows then outnumber the two sets of possible outputs together
(Section~\ref{sec:diagonal}).

\section{Finite types, gluing and locality}\label{sec:local}

To count outputs from different sources we must compare pairs of vertices
in different marked graphs. Two isolated vertices, for example, may be
joined by a formula asking whether there are two red vertices elsewhere.
Their neighborhoods alone cannot answer the question. We shall separate
the information local to a pair from the truth values of finitely many
sentences shared by all pairs in the graph. For this purpose it is
convenient to evaluate every formula on the original input, even when
the transduction uses several copies.

\subsection{Copying and composition}\label{sec:copy}

A rule on a graph with finitely many arbitrary unary predicates, or \emph{marks},
has potential vertices \((x,i)\) with origin \(x\) and tag \(i\in[k]=\{1,\ldots,k\}\),
where \(k\ge1\). A unary bit \(D_i(x)\) selects the slot \((x,i)\). The edge test
for ordered tags \(i,j\) is a fixed FO formula \(\eta_{ij}(x,y)\) on the marked
input. We require symmetry, obtainable by disjunction with the transpose, and
suppress loops for simple outputs. Different tags may share an origin. A mark can
record the truth set of a domain formula or implement induced selection. Allowing
arbitrary selection bits thus gives an upper bound on the possible outputs.

This format covers both the single-variable interpretations and the copying
conventions discussed in Appendix~\ref{app:quantifiers}. Indeed, a marking of a
copied graph gives one predicate per layer on the origins. Equality requires both
tags and origins to agree. Within a layer adjacency is input adjacency, and clone
links between layers test equality of origins. An existential quantifier over
a copied vertex expands into a finite disjunction over its tag with an existential
quantifier over its origin. Negation and conjunction commute with
the translation, which therefore works by induction even for formulas evaluated
before the final selection. Marks given before copying can be shared across layers.

For two successive rules with \(k\) and \(\ell\) slots, a single rule with
\(k\ell\) slots suffices for containment. The second marks give separate predicates
on each first slot, extended arbitrarily on unused slots. A quantifier in the
second rule ranges only over slots selected by the first, so the substitution is
\[
    \exists z\,\psi \quad\longmapsto\quad
    \bigvee_{i=1}^k\exists z\,\bigl(D_i(z)\land\psi^{i}\bigr).
\]
Here \(\psi^i\) assigns first tag \(i\) to \(z\). Intermediate adjacency becomes
the corresponding first test with its loop convention, and equality compares
first tags and origins. The final domain bit is the conjunction of the two
selection bits. With separate predicates for all original marks, formula
induction gives exactly the second answers. An intervening isomorphism simply
pulls the second marks back to the named slots, even if chosen in response to
the entire first image.

The same substitution works without copying. Conversely, under the
convention that the clones of each vertex form a clique, a coloring of
the layers lets us simulate a tagged rule. One designated layer carries
the input adjacency, and every vertex outside that layer has a unique
clone link into it identifying its origin. For containment we need only
the outputs obtained with the intended coloring.

\subsection{Comparison types and gluing}\label{sec:glue}

In an undirected graph \(H\) with \(p\) unary predicates, \(B_r(\bar x)\) denotes
the induced structure on the union of the closed radius-\(r\) balls about the
entries of \(\bar x\), with this tuple distinguished. Distance is shortest path
length, infinite between components, and tuple entries may coincide. The
quantifier rank of a formula is its maximum depth of quantifier nesting.

The type \(\operatorname{tp}_q(H,\bar x)\) describes what can be seen in \(q\)
successive choices of vertices starting with the \(m\) entries of \(\bar x\).
At rank zero it is the complete atomic diagram, giving all equalities, adjacencies
and unary predicates on these entries. At rank \(q+1\) it consists of the diagram
and the \emph{set} of rank-\(q\) types obtained by appending a vertex. Counting
two binary tests and \(p\) unary ones gives the bounds
\begin{equation}\label{eq:types}
    T(0,m)=2^{2m^2+pm},\qquad T(q+1,m)=T(0,m)\,2^{T(q,m+1)}.
\end{equation}
A type is definable at its own rank. Its formula asserts the diagram, the
existence of each listed extension and the nonexistence of every other possible
extension, using the formulas of the preceding rank.

Equivalently, two tuples have the same rank-\(q\) type if, for \(q\) successive
choices in either structure, each choice can be matched in the other while
preserving the atomic diagram. This follows inductively from equality of the
extension sets. Induction on formulas, with the matching property for existential
quantifiers, gives agreement on all formulas of rank at most \(q\). Forgetting
entries or predicates and lowering the rank preserve agreement.

The matching characterization gives three ways of assembling larger
structures from smaller ones. The first applies to distant balls, the
second to a path with branches attached and the third to a vertex of
unbounded degree. All comparisons are at rank \(q\).
\begin{enumerate}
\item\label{rule:union} \emph{Disjoint unions.} Suppose disjoint anticomplete
pieces are paired with equal types, including any distinguished entries in
each piece. Matches in different pieces are independent, since each piece
receives at most \(q\) choices and all cross-piece atomic tests are fixed.
\item\label{rule:attach} \emph{Attachment at named vertices.} Suppose
each vertex of a common named graph is identified with the root of a
piece, with consistent marks, no further overlaps and no other edges.
Equal rooted types of corresponding pieces suffice for agreement with
all common vertices named, since the matches within each piece fix its
root and hence agree on the entire named graph.
\item\label{rule:children} \emph{Capped multiplicities at a root.} Suppose two matched
vertices have the same marks, with child subtrees attached by a single edge
to each child root. Distinguished subtrees are paired individually with equal
types, including their roots and additional distinguished entries. For the
remaining subtrees it suffices that the counts of each rooted type agree after
capping at \(q\), that is, replacing \(a\) by \(\min(a,q)\). At the first
visit to a subtree there is an unused partner of its type, since a count below
\(q\) is exact and fewer than \(q\) partners have been used. Matching the roots
preserves the only possible edges to the parent.
\end{enumerate}

We shall often assemble more of a graph than a formula needs to see.
For \(h\ge0\) we restrict the comparison to \(B_h(\bar x)\) by guarding each quantifier
by distance at most \(h\) from some entry of \(\bar x\). A disjunction
over walk lengths \(0,\ldots,h\), with equality at zero, tests this
distance at rank at most \(h\). Induction on formulas therefore translates
a rank-\(q\) test on the balls at rank at most \(q+h\). The guards still
define the same sets in any induced subgraph containing the balls, since
it contains the shortest paths from their centers.

\subsection{Locality with ambient sentences}

We use a finite form of Gaifman locality. For the counting argument we
need explicit bounds on the local comparison rank and a finite list of
sentences evaluated on the original marked graph, shared by all pairs in
that graph. A basic local sentence here asks for \(j\) vertices at pairwise distances \(>2a\), each
satisfying the same test determined inside its own radius-\(a\) ball. The test may use a
smaller radius. The sentence is evaluated in the \emph{entire marked graph}.

\begin{lemma}[Locality with ambient sentences]\label{lem:local}
For each \(f\ge0\) and each tuple length \(m\ge1\) there are a radius \(R_f\), a rank
\(q_{f,m}\) and a finite list \(\Sigma_{f,m}\) of basic local sentences such that the
rank-\(f\) type of \(\bar x\) in the whole graph is determined by
\begin{equation}\label{eq:local}
    \left(\operatorname{tp}_{q_{f,m}}(B_{R_f}(\bar x),\bar x),
    \ (\mathbf{1}[H\models\sigma])_{\sigma\in\Sigma_{f,m}}\right).
\end{equation}
Here \(H\) denotes the ambient marked graph. In particular this works between different graphs.
\end{lemma}

\begin{proof}
We induct on \(f\) for all tuple lengths simultaneously. At rank zero the
atomic diagram is visible with radius and rank zero and an empty sentence
list. For the induction step let \(r=R_f\) and \(t=q_{f,m+1}\). To match
a new vertex we must reproduce the rank-\(t\) type of the extended tuple
inside its radius-\(r\) balls. Beyond distance \(a=2r+1\) the new ball is
disjoint and anticomplete to all the old balls. The question then is how
to detect a distant occurrence of a prescribed singleton type.

Among occurrences at pairwise distances \(>2a\), at most \(m\) can
lie within \(a\) of the tuple. This suggests counting up to \(m+1\)
such occurrences in the whole graph and comparing with the maximum
number near the tuple. For the local comparison we use
\[
    R_{f+1}=5a+2,\qquad q_{f+1,m}=t+r+3a+m+2.
\]
The new list contains \(\Sigma_{f,m+1}\) and, for each possible rank-\(t\)
singleton type \(\tau\) in a radius-\(r\) ball, the sentences asking for
\(j\) vertices of this local type at pairwise distances \(>2a\), for
\(1\le j\le m+1\). Restriction as in Section~\ref{sec:glue} makes these basic
local sentences of radius \(a\). By~\eqref{eq:types} we have added at most
\((m+1)T(t,1)\) entries.

Suppose two tuples agree on the new data and a vertex extends one of them.
If it lies within \(a\) of the tuple, the existence of a vertex there with
the prescribed extended local type is itself a local test of rank at most
\(1+\max(a,t+r)\), since the balls lie within \(a+r\) of the tuple.

Beyond \(a\), the disjoint union rule (item~\ref{rule:union} of
Section~\ref{sec:glue}) reduces the problem to finding the singleton type
\(\tau\) at distance \(>a\), since rank \(t+r\) already determines the old
local type. If \(\tau\) occurs in the annulus of distances \(a<s\le3a\)
on either side, it occurs there on both sides by a test of rank at most
\(1+\max(3a,t+r)\).

If this annulus is empty of occurrences, the given witness lies beyond \(3a\).
Let \(u\) be the largest size of a set of occurrences within \(a\) of the tuple
at pairwise distances \(>2a\). Each coordinate accounts for at most one member,
so \(u\le m\). Both tuples give the same \(u\), since tests for sizes
\(1,\ldots,m\) have rank at most \(m+\max(2a,t+r)\). Paths comparing near
vertices stay within \(3a\) of the tuple, and the annulus test uses balls within
\(3a+r\). All tests therefore fit the stated bounds.

The remote witness extends a maximum near packing to size \(u+1\).
By the ambient sentence for this size, the other graph also contains
a packing of \(u+1\) occurrences. At least one lies beyond \(a\) and
therefore supplies the required match. Since the argument works in
either direction, the inherited sentences and the induction hypothesis
give equality of the extension types.
\end{proof}

\subsection{Local answers and predictions for distant pairs}\label{sec:tables}

For finitely many binary formulas let \(f\ge1\) bound their ranks and let
\(R=R_f,\ q=q_{f,2},\ \Sigma=\Sigma_{f,2}\) and \(L=2R+1\).
We call a pair \emph{close} if its distance is at most \(L\) and \emph{far}
otherwise. For each ordered tag pair and each fixed vector of ambient sentence
values, \eqref{eq:local} gives a table of answers on rank-\(q\) local pair
types. On a far pair the two balls are disjoint and anticomplete, so
the \hyperref[rule:union]{disjoint union rule} gives a second table
indexed just by the two rank-\(q\) singleton ball types. Unrealized
entries may be set to zero. The sizes of both tables are independent
of the order and degree of the graph.

After we omit blocks, the singleton types will still be available even
when we can no longer tell whether the pair was far. For a close pair
the far table gives only a \emph{prediction}. The transport arguments
of Section~\ref{sec:erase} explain why this prediction is correct on
the close pairs whose short paths we lose.

\section{Incidence graphs and stability}\label{sec:stable}

The two graphs in Figure~\ref{fig:blocks} play different roles throughout the
proof. Our transductions act on the shadow, but we analyze their formulas in
the incidence graph. There, large girth makes the relevant balls trees and
also restricts the patterns that can occur in the shadow itself.

Let \(\mathcal H\) be a family of distinct \(d\)-subsets of \([n]\), called
blocks, with \(d\ge3\). Its incidence graph \(H\) has separate vertices for
points and blocks, joined by membership. The shadow \(G\), also called the
\emph{2-section} or \emph{primal graph}, joins distinct points in a common
block. With \(P\) marking the points, its edge formula on this domain is
\[
    x\ne y\ \land\ \exists z\,\bigl(\neg P(z)\land E(x,z)\land E(y,z)\bigr).
\]
Replacing edge atoms by this formula and restricting quantifiers to points
pulls every rule on \(G\) back to \(H\), by formula induction. All marks on
points, including copy choices, extend by zero on blocks. Thus the analysis
can use distances in \(H\) while the available output origins are still
points of \(G\).

Girth is the shortest cycle length, infinite for a forest. In girth \(>2h+1\)
every radius-\(h\) ball is a tree. Indeed, a shortest-path tree from the
center turns any extra edge into a cycle of length at most \(2h+1\).
Likewise two different simple paths with the same endpoints give a cycle of
length at most the sum of their lengths, between a divergence and a reunion.

The girth assumption in the opening example has two uses. Two blocks
supporting the same shadow edge would give a four-cycle, while three
different blocks supporting the edges of a triangle would give a six-cycle.
Thus in incidence girth \(>6\) every shadow edge \(xy\) has a unique
supporting block, namely
\[
    \{x,y\}\cup\bigl(N(x)\cap N(y)\bigr),
\]
where \(N\) denotes the open neighborhood in the shadow. Every block occurs
in this way, so distinct labeled families have distinct labeled shadows.
Uniqueness of the support alone would not suffice. If in Figure~\ref{fig:blocks}
we replace \(e_2\) by \(\{1,4,7,8\}\), the edge \(01\) still belongs only
to \(e_0\), but \(4\) becomes a common neighbor of its ends. The three
points \(0,1,4\) now lie on an incidence six-cycle.

More generally, in incidence girth \(>2s\) all points of a simple shadow cycle
of length \(s\) lie on one block. Indeed, the supporting blocks on the edges
split the cycle into maximal runs with constant block. If there are at least
two runs, their boundary points are distinct. Alternating the initial point
of each run with its block gives a closed incidence walk of length at most
\(2s\) without immediate reversal, including at the join. A shortest nonempty
segment between repetitions would be a cycle of length at most \(2s\).

In particular, in girth \(>8\) every complete two-by-two rectangle lies on
one block. A half-graph of order four contains two such rectangles, on rows
\(1,2\) and columns \(2,3\), and on rows \(2,3\) and columns \(3,4\).
They share the edge \((2,3)\), so their blocks coincide, forcing the missing
edge \((3,2)\). In girth \(>12\) the six required edges of a co-matching of
order three would likewise place all six points on one block. Neither
argument uses edges within the lists.

\subsection{Ladders in trees and in transduction images}

For the stability assertion we have to control the order patterns of arbitrary
edge formulas. A \emph{ladder} in a binary relation consists of two lists
giving exactly the bits \([i\le j]\). The entries within each list are distinct
because their patterns differ. We allow the lists to overlap here, as can
happen to the origins of disjoint lists of copied vertices.

\begin{lemma}\label{lem:trees}
Fix a finite palette, a rank \(v\) and a height bound \(h\). On rooted trees of height at most
\(h\), ladders have uniformly bounded length in every relation determined by the rank-\(v\)
type of the root and two ordered vertices. The determining set of types may vary with the
tree.
\end{lemma}

\begin{proof}
We induct on tree height, starting with the trivial case of a single
vertex. The opposite bits above and below the diagonal will force a long
ladder into a single child subtree, because entries in different subtrees
can be compared separately.

If ladders of unbounded length occurred at the next height, deleting the
at most two indices involving the root would still leave unbounded lengths.
Let \(A_i,B_i\) be the child subtrees containing the row and column at
index \(i\), respectively. Each has a rank-\(v\) type with its root and
the corresponding entry distinguished. There are only finitely many
pairs of such types. Retaining a largest class of indices in each ladder
makes the two types constant by role and still leaves unbounded lengths.

For \(i<j\), suppose \(A_i\ne B_j\) and \(A_j\ne B_i\). In comparing the
two cross pairs we can match their pointed subtrees by role. Forgetting
the points leaves the same multiset of two rooted types removed on each
side, so the remaining subtrees also pair by type. By the capped-multiplicity
rule (item~\ref{rule:children} of Section~\ref{sec:glue}), the two cross
pairs have equal types in the rooted tree, contradicting their opposite bits.

Consequently for every \(j>1\) we have \(B_j=A_1\) or \(A_j=B_1\).
On at least half these indices one role lies in a fixed child subtree.
If two opposite entries lay outside it, their indices would again give
both cross inequalities. Thus after losing at most one more index we have
a ladder inside this subtree. Equal pair types there, with the child root
named, give equal pair types in the whole tree by gluing to the unchanged
exterior. The induced relation would therefore admit arbitrarily long
ladders at the smaller height, contrary to the induction hypothesis.
\end{proof}

To apply the lemma it suffices to bring all entries of a long ladder into a
single ball of bounded radius. Once the singleton types are fixed, every
entry disagreeing with the far prediction supplies a distance bound. One
of the two triangular parts of the ladder always supplies enough such bounds.

\begin{proposition}\label{prop:stable}
Let \(H_1,H_2,\ldots\) be finite incidence graphs of girth tending to infinity. For each fixed
marked rule with any fixed copying factor, the heights of its outputs on the corresponding
shadows are uniformly bounded. The incidence graphs form a nowhere dense class.
\end{proposition}

\begin{proof}
Suppose a fixed rule on the shadows produces arbitrarily long half-graphs.
For its pulled-back edge tests let \(R,q,L,\Sigma\) be the locality data of
Section~\ref{sec:tables}. Passing at each length to a largest class of indices
with the same pair of tags and the same two singleton ball types leaves
unbounded lengths. In each graph the far table now gives a single bit for
all row--column pairs.

A prediction of zero makes all the ones close pairs. In particular the
first row is within \(L\) of every column and every row is within \(L\)
of the last column, so all entries are within \(2L\) of the first row.
For a prediction of one we use the strict lower triangle instead.
The last row is within \(L\) of every preceding column, and every row
after the first is within \(L\) of the first column. After deleting the
two extreme indices, all remaining entries are therefore within \(2L\)
of the original last row.

In either case a ball of radius \(2L+R\) contains all the required balls.
On sufficiently late inputs this larger ball is a tree. With its center
named, the rank-\((q+R)\) type of a pair determines its local rank-\(q\) type
by restriction. The ambient vector is common to all pairs in the graph.
Thus a set of rooted tree types determines the relation on the chosen
lists, contrary to Lemma~\ref{lem:trees}. The finitely many earlier inputs
have bounded output orders even with copying.

For nowhere denseness we must bound the order of clique minors at every
fixed depth \(r\ge0\). Such a minor uses disjoint connected sets of internal
radius at most \(r\), linked pairwise by edges. Three sets already give a
cycle of length at most \(6r+3\), since within each set we can join the two
attachment points by a simple path of length at most \(2r\), possibly zero.
Together with the three links these paths form the cycle. Hence late graphs
exclude even a triangle at depth \(r\), and the finitely many earlier orders
give the required bound. The common-block formula gives the one-way
interpretation.
\end{proof}

Only the fixed pullback of the tests and the tree structure of balls entered
the height argument. It applies equally to rules acting directly on marked
graphs of girth tending to infinity.

\section{A uniform count over large-girth sources}\label{sec:forest}

A later source may have arbitrarily many vertices and arbitrarily large
degrees. Yet an output of order \(n\) uses at most \(n\) distinct origins.
We show that, at sufficiently large incidence girth, the information about
these origins takes only \(O(n)\) bits before labels are assigned. The same
description will work for all source orders and block sizes.

For two fixed rules with \(k,\ell\) slots we may ignore the intermediate
biclique restriction and pull the composed rule back to the incidence graph.
It has \(P=k\ell\) slots per origin. Its locality data \(R',q',\Sigma'\)
from Section~\ref{sec:local} and \(L'=2R'+1\) depend only on the composition,
since the common-block formula is independent of block size. For \(n\ge1\)
the girth threshold will be
\[
    g_{\mathrm{later}}(n)=2(L'n+R')+3 .
\]

\begin{lemma}[Labeled forest record]\label{lem:forest}
Over the union of \emph{all} incidence sources of girth \(>g_{\mathrm{later}}(n)\), all marks
and all selections, the number of different labeled outputs on \([n]\) is at most
\begin{equation}\label{eq:forest}
    n!\,2^{H_0n}\le 2^{C n\log_2(2n)}
\end{equation}
for explicit constants \(H_0,C\) depending only on the fixed rule.
\end{lemma}

\begin{proof}
Let \(F\) be the induced union of the radius-\(R'\) balls about the selected
origins. Two distinct origins are linked if their distance is at most \(L'\),
and the components of this link graph are called \emph{clusters}. Different
clusters have disjoint anticomplete balls. Conversely, a shortest path for
a link lies in the union of the two balls, since each of its vertices is
within \(R'\) of an end. Thus the components of \(F\) correspond exactly to
the clusters. For a cluster of \(j\) origins, chaining links puts the component
within distance \((j-1)L'+R'\) of any one of them. The girth hypothesis
therefore makes \(F\) a forest.

Even a single ball in \(F\) can be arbitrarily large. To connect the
selected origins in a cluster, however, it suffices to realize a spanning
tree of its link graph by shortest paths. Starting with one origin per
cluster, including singleton clusters, this adds at most \(L'\) vertices
per link. The resulting subforest \(K\) has at most \(M=(L'+1)n\) vertices.

Since \(K\) is connected within each component of \(F\), every component
of \(F-K\) attaches to \(K\) by a single edge. At each vertex of \(K\)
the branches hanging there form, together with that vertex, a rooted piece
with the original marks. Its rank-\((q'+R')\) type is all we shall need.

Indeed, suppose two such forests have the same \(K\) with the same
selected slots and rooted types at corresponding vertices. By the
attachment rule (item~\ref{rule:attach} of Section~\ref{sec:glue}) they
agree at rank \(q'+R'\) with \emph{all} vertices of \(K\) named.
Restriction gives rank-\(q'\) agreement on the two balls of any selected
pair, even at a repeated origin. These are the original balls, since
shortest paths from their centers remain in \(F\). By Lemma~\ref{lem:local}
the only further information needed for the edge tests is the vector
\[
    \big(\mathbf{1}[H\models\sigma]\big)_{\sigma\in\Sigma'}
\]
on the entire marked source \(H\). A component disjoint from \(F\) may
affect this vector, which is common to all pairs.

Rooting the components of \(K\), ordering them and ordering the children at
each vertex gives a parenthesis word of length \(2|K|\). The opening and closing
bits recover every parent and each component break. In order of first visit,
each vertex carries its rooted type, using
\(w'=\lceil\log_2(T(q'+R',1)+1)\rceil\) bits in the composition's vocabulary,
and a \(P\)-bit mask of occupied slots. Listing these slots in visit order
and then tag order leaves just one permutation of \([n]\) to assign their
labels, including when several slots share an origin.

Any two realizations of the same data therefore give identical labeled
outputs, even across different marked sources. Including the choice of
\(|K|\) and the single ambient vector, there are at most
\[
    n!\,(M+1)\,2^{(2+w'+P)M+|\Sigma'|}
\]
records. Since \(M+1\le2^M\) and \(n!\le n^n\), \eqref{eq:forest} follows
with \(H_0=(3+w'+P)(L'+1)+|\Sigma'|\) and \(C=H_0+1\).
No factor depends on how many sources realize a record.
\end{proof}

For the diagonal construction we also need a computable list containing
all possible outputs. Since the list may contain spurious graphs, we can
avoid deciding which records arise from a source of the required girth.

\begin{lemma}[Effective cover]\label{lem:effective}
One can compute a finite list containing every output in Lemma~\ref{lem:forest},
of size at most \(2^{C^* n\log_2(2n)}\), where
\[
  s=q'+R',\qquad C^*=C+P^2T(s,2).
\]
\end{lemma}

\begin{proof}
Every piece hanging at a vertex of \(K\) has height at most \(R'\). Indeed,
each of its vertices is within \(R'\) of a selected origin, and a shortest
path to that origin lies in \(F\) and passes through the root of the piece.
We can bound the branching as well. Working from the leaves towards the
root, whenever \(a\) children have the same rooted rank-\(s\) type we
retain exactly \(\min(a,s)\) of them. The
\hyperref[rule:children]{capped-multiplicity rule} preserves the type at
each step, so the resulting tree has at most \(sT(s,1)\) children per vertex.

We enumerate the marked rooted trees within these two bounds in a fixed
order and compute their types recursively. For each type the first tree
of that type serves as its canonical representative. Thus a choice of
types in a record of Lemma~\ref{lem:forest} specifies a single forest
obtained by gluing the representatives to \(K\).

It need not be possible to recover the ambient sentence values from
this forest. Instead we allow every binary table indexed by ordered tag
pairs and rank-\(s\) pair types. In any realization the ambient vector is
common to all pairs, and each rank-\(s\) pair type in the original forest
determines the local rank-\(q'\) type by restriction. Thus some table gives
the correct answer for every tag pair. By the
\hyperref[rule:attach]{attachment rule}, replacing the pieces preserves
the rank-\(s\) pair types, even at repeated origins.

An ill-formed mask or a nonsymmetric output can be discarded. The
\(P^2T(s,2)\) extra bits for the table are paid once per record,
regardless of the number of sources it represents. By~\eqref{eq:forest}
the resulting list has size at most
\[
    M_{\mathrm{later}}=n!\,2^{H_0 n+P^2T(s,2)}
    \le 2^{C^* n\log_2(2n)} .
\]
The first bound keeps the cost of assigning labels separate from that
of describing the forest. We shall use it in Section~\ref{sec:diagonal}.
\end{proof}

\section{Omitting blocks from the intermediate description}\label{sec:erase}

For sources of the target order the girth will be large compared with the
locality radius, but the union of all relevant balls may contain cycles.
The forest count therefore gives way to a local argument. If the branches
at a block are interchangeable, one intermediate edge whose origins are
joined by a short path through the block would give all the edges between
two disjoint sets of \(b\) representatives. The exclusion of \(K_{b,b}\)
prevents this.

We need to recognize such blocks by a finite coloring of the points. The
color of a point must work for all its incident blocks, although the branch
we want to compare depends on which direction leads back to the block.
At a point of high degree we can afford a bounded number of exceptions.

For the current sources let \(S,U\) be the two rules, with \(k,\ell\)
slots, respectively. For a threshold \(b\ge1\) let \(d\ge\max(3,2b)\) and
let \(H\) have \(n\) points and \(m\) blocks of size \(d\). If \(p_S,p_U\)
count marks other than domain bits, then \(p=1+p_S+k+k(p_U+\ell)\)
predicates suffice. These comprise the point predicate, the first marks
and domain bits, and a separate copy of the second marks and domain bits
for each first slot. The second choices may depend on the entire first image.

For the uniform bound on the number of erasable blocks we allow
\emph{every assignment} of the \(p\) predicates on \(V(H)\), even of the
predicate reserved for points. The block family still determines which
vertices are points. When we pull back a transduction, the point predicate
marks exactly those vertices and all other predicates extend by zero on
blocks, as in Section~\ref{sec:stable}.

\subsection{A finite coloring of the points}

Here \(R,q,\Sigma,L\) are the locality data of Section~\ref{sec:tables} for
the \emph{first} edge tests after pullback. Around a block we need room for
short paths and the radius-\(R\) balls at their ends. The comparison rank
must allow us both to test distances up to \(L\) and to restrict to those
balls. Reserving one further choice to distinguish an endpoint in a branch
leads us to take
\[
    W=4L+10,\qquad v=q+R+L+2,\qquad u=v+1 .
\]
We assume incidence girth \(>4W+10\). All balls of radius at most \(W\)
are trees, and any simple path of length at most \(L\) between distinct
vertices is shortest and unique among such paths. For a neighbor \(y\)
of \(x\) and \(1\le h\le W\), the \emph{child tree} at \(y\) is its component
in \(B_h(x)-x\), rooted at \(y\), of depth at most \(h-1\). All types here
are computed before any deletion.

At each point \(x\) the incident blocks fall into at most \(a_1=T(u,1)\)
classes according to the rooted rank-\(u\) type of their child trees in
\(B_{W-1}(x)-x\). An incidence is \emph{exceptional} if its type occurs
at most \(u\) times at \(x\). The color of \(x\) consists of its marks and
the histogram of these types capped at \(u+1\). Thus
\begin{equation}\label{eq:colors}
    a_0=2^p(u+2)^{a_1},\qquad K_0=u a_1
\end{equation}
bound the number of colors and the number of exceptional incidences at any
one point, respectively, independently of \(n,m\) and the maximum degree.
We call a block \emph{erasable} for this marking if its \(d\) points have
one color and none of its incidences is exceptional.

For \(x\) on an erasable block \(e\), the \emph{arm} \(A_x\) is the component
of \(B_W(e)-e\) rooted at \(x\). It consists of \(x\) and exactly the child
trees in \(B_{W-1}(x)\) other than the one toward \(e\), since this ball
lies in \(B_W(e)\) and a path entering the arm has at most \(W-1\) further
steps.

The extra unit in the cap pays for the direction back to \(e\).
The type of the removed child may depend on \(x\), but its multiplicity
was at least \(u+1\). After removal at least \(u\) children of that
type remain, and all counts below \(u+1\) are unchanged. The common
color therefore determines the remaining histogram at cap \(u\) without
identifying the removed type. By the
\hyperref[rule:children]{capped-multiplicity rule}, all arms have the
same rooted rank-\(u\) type.

\subsection{Transporting the endpoints of an edge}

An edge between every two arms would not by itself give a biclique.
The endpoint chosen in one arm might depend on the other arm.
We need a single representative of each role in each arm that works
against \emph{all} the opposite representatives in other arms.

\begin{lemma}[Transport across a block]\label{lem:transport}
If the selected first image belongs to \(\mathcal B_b\), no edge of that image between
distinct origins has a simple path of length at most \(L\) between its origins through an
erasable block.
\end{lemma}

\begin{proof}
Suppose a first-image edge between \((a,i)\) and \((c,j)\) has a short path
between its origins through \(e\). The ends lie in distinct arms \(A_x,A_y\)
within distance \(L\) of \(e\). In every arm the equality of rooted types
at rank \(u=v+1\) supplies a representative of \(a\) with the same pointed
rank-\(v\) type, with the arm root named. Independently we obtain such a
representative of \(c\) in each arm. This single choice per role and arm
preserves the marks, including domain bits, as well as the depth from the
arm root, which is at most \(L-1\le v\).

For any two distinct target arms we can now match the pointed arms by
role and the remaining \(d-2\) by their common unpointed type. No arm
has to realize both endpoints at once. The
\hyperref[rule:children]{capped-multiplicity rule} gives the original
rank-\(v\) ordered pair type in \(B_W(e)\) with \(e\) named. Since
\(L+R\le W\), both radius-\(R\) balls lie in this tree, and \(v\ge q+R\)
allows restriction at rank \(q\). The ambient sentences are unchanged,
so Lemma~\ref{lem:local} gives the original edge answer on every cross pair.

As \(d\ge2b\), there are disjoint sets of \(b\) arms for the two roles.
Their fixed representatives, with the prescribed tags, form a forbidden
biclique on selected slots with distinct origins. The two depths need not
agree, and any erasable block along the path suffices.
\end{proof}

\subsection{The far answer on a lost path}\label{sec:rare}

After a block is omitted, a selected pair of distinct origins with no
remaining short path might have been far all along, or it might have
lost a short path through the block. In the latter case the true edge
answer is zero by Lemma~\ref{lem:transport}. We can use the far table in
both cases if it too predicts zero on every lost path.

Two facts explain when this is possible. Even without moving the endpoints,
the biclique exclusion forces a positive prediction on a close pair to
involve a type with few occurrences. This gives a bound on the cost of
listing exceptions. Under the full erasure criterion we can move both
endpoint types far apart and rule out exceptions altogether.

Let \(A=T(q,1)\), and let \(B_L\) bound the number of vertices in any
incidence ball of radius \(L\). Counting walks from its center gives, for
maximum degree at most \(\Delta\), the choice
\begin{equation}\label{eq:ball}
    B_L=\sum_{j=0}^L\max(2,\Delta)^j,
\end{equation}
where the sum includes the center. Each singleton type includes the whole
selection vector, so an allowed role is selected at every occurrence of the
type. We count occurrences on \emph{points} and call the type \emph{rare}
if there are at most \(2bB_L\) of them.

\begin{lemma}[Rare endpoints]\label{lem:rare}
In a biclique-free first image at threshold \(b\), every true far cell between selected roles
has a rare type on at least one side. The number of unordered selected copied pairs of
different origins at distance at most \(L\) for which the far table says one is at most
\begin{equation}\label{eq:rare}
    J=2b A k^2 B_L^2.
\end{equation}
\end{lemma}

\begin{proof}
Suppose both types occur more than \(2bB_L\) times. We can find \(b\)
points of one type followed by \(b\) of the other, all pairwise far,
since at each choice the previous radius-\(L\) balls forbid fewer than
\(2bB_L\) points. This works even when the types coincide. A true far
cell would give a forbidden biclique on the selected slots.

Each pair in the count therefore has an end among at most \(2bAB_L\)
rare points. With at most \(B_L\) partners per such point and \(k^2\)
tag pairs, we obtain~\eqref{eq:rare} even if some pairs are counted twice.
\end{proof}

The role of nonexceptionality goes beyond equalizing the arms. At every
point of the block it gives a second direction of the same type as the
direction toward the block. We can use that direction to increase the
distance of an occurrence from the block by two.

\begin{lemma}[Outward transport]\label{lem:outward}
Under the full erasure criterion, if the first image belongs to \(\mathcal B_b\), the far
answer is zero on every selected pair of different origins whose short path goes through an
erasable block. This conclusion requires no degree cutoff.
\end{lemma}

\begin{proof}
For one endpoint at distance \(j\) from the block \(e\), \(1\le j\le L\),
the one-point comparison in Lemma~\ref{lem:transport} realizes its rank-\(q\)
singleton radius-\(R\) type at distance \(j\) in every arm. We show that
whenever \(j\le R\), the same assertion holds at distance \(j+2\).

Indeed, for any \(x\in e\) an occurrence in a different arm lies at distance
\(j+1\) from \(x\) along the path through \(e\). A shorter route would also
lie in the tree \(B_W(e)\). In \(B_{W-1}(x)\) this occurrence therefore
belongs to the child tree toward \(e\). Nonexceptionality provides a second
child tree of the same rooted rank-\(u\) type. One choice matches the
occurrence into this second tree at rank \(v\). In comparing \(B_{W-1}(x)\)
with itself we interchange these two children and leave all others fixed.
By the \hyperref[rule:children]{capped-multiplicity rule} we have
rank-\(v\) agreement with \(x\) and the occurrence distinguished.
This preserves both the distance \(j+1\) from \(x\) and the singleton
type, since
\[
    j+1\le L\le v,\qquad q+R\le v,\qquad j+1+R\le W-1 .
\]
In \(B_W(e)\) the new occurrence lies in \(A_x\) at distance \(j+2\)
from \(e\). These distances from the centers are ambient distances.

The induction carries only the singleton type and its distance. At each
step we return to the original unpointed rank-\(u\) comparison, so
iteration costs no further rank. Since \(R\ge1\) and \(R+2\le L\), each
role reaches a distance in \([R+1,L]\) in every arm. Occurrences in
distinct arms must now be far. Their tree path through \(e\) has length
at least \(2R+2\), and any path of length at most \(L\) would lie in
\(B_W(e)\) because \(2L\le W\). A true far answer would again give a
biclique on \(b+b\) disjoint arms.
\end{proof}

\section{Reconstruction from the retained blocks}\label{sec:decode}

When blocks are omitted, a short path can disappear altogether, or a
surviving path can lose branches that mattered to an edge formula.
Section~\ref{sec:rare} settles the first case. For a surviving path we
use the retained graph to locate the path and the original branch types
to reconstruct what the formula saw along it. The types we need can be
recorded before we know which pair of vertices will be queried.

Let \(0\le z\le m\) be an integer. We consider any collection of labeled
families as in Section~\ref{sec:erase} for which every assignment of the
\(p\) predicates on the incidence graph leaves at least \(z\) erasable
blocks. Which blocks qualify may depend on the marking. Once it is given,
we omit exactly \(z\) of them simultaneously, retaining all points. In the
remaining incidence graph \(H^-\) the retained blocks are named by their
subsets of \([n]\) in lexicographic order. We shall prove the stronger
bound obtained by counting exactly \(m-z\) retained blocks with no
correction list; the two sums in the statement also accommodate a
reconstruction based only on the rare-endpoint estimate.

\begin{lemma}[Current sources]\label{lem:decode}
Put \(D=\binom nd\). With a common degree bound \(\Delta\) in \eqref{eq:ball} and \(J\) as in
\eqref{eq:rare}, the number of labeled order-\(n\) second outputs over all these sources and
choices whose first image belongs to \(\mathcal B_b\) is at most
\begin{equation}\label{eq:cost}
    F(n,m,z)=n!\,2^{c(1+n+dm)}
    \left(\sum_{j=0}^{m-z}\binom Dj\right)
    \left(\sum_{i=0}^{J}\binom{(kn)^2}{i}\right),
\end{equation}
with a fixed \(c\) specified below. A binomial coefficient beyond its upper index is zero.
\end{lemma}

\begin{proof}
It suffices to determine the selected first image on its named slots,
together with the second marks and selections there. The second rule then
has a unique output, with at most \(n!\) assignments of the final labels
if its order is \(n\).

The marks on retained vertices identify all selected slots and give the
second choices. For slots of a single point we retain the first-image edge
bits directly, including allowed loops. For distinct origins we use the
local and far tables of Section~\ref{sec:tables}, retaining both tables
and the original \(\Sigma\) vector once for the whole graph.

To recover the types indexing the tables, we associate with each retained
vertex \(x\) and each \(1\le h\le R\) the histogram of rooted rank-\(q\)
child types in the \emph{original} \(B_h(x)\), capped at \(q+2\). The
histogram includes all original neighbors. For each retained incidence in
both directions \(x\to y\) we also specify, at every such depth, the original
child type at \(y\). Even a retained branch can have its type affected by an
omitted block. Since there are at most \(A\) types at each depth, we can
preserve this information without naming any discarded neighbor.

Suppose two distinct origins have no short path in \(H^-\). The marks
and full histograms at depth \(R\), lowered to cap \(q\), determine the
original singleton types by the
\hyperref[rule:children]{capped-multiplicity rule}. Hence we know the
far prediction without knowing whether the pair was originally far.
It is correct for an originally far pair by locality. Otherwise the
short path crossed an omitted block, so both the true answer and the
far prediction are zero by Lemmas~\ref{lem:transport} and~\ref{lem:outward},
respectively.

If a short path \(x_0,\ldots,x_s\) between the two distinct origins
survives in \(H^-\), it must be the unique original short path between
them. Both origins are points of the bipartite incidence graph, so \(s\)
is even. Thus \(s\le L=2R+1\) implies \(s\le2R\), and the two original
radius-\(R\) balls meet. Their union consists of the path together with
the branches off it at each \(x_i\) to depth
\[
    h_i=R-\min(i,s-i).
\]
Indeed, \(s+R\le W\) puts the path, the union and all shortest paths
witnessing membership in the tree \(B_W(x_0)\). A vertex in a branch at
\(x_i\) reaches the nearer endpoint in its depth plus \(\min(i,s-i)\)
steps.

At \(h_i=0\) only the marks at \(x_i\) are needed. At positive depth we
must subtract the one or two directions along the path from the original
histogram at \(x_i,h_i\). The directed child types tell us which entries
to subtract, including their multiplicities.

\begin{samepage}
An internal vertex can lose two children of the same type. For \(q\ge1\)
a cap of \(q+1\) would identify counts \(q+1\) and \(q+2\), although
subtracting two leaves \(q-1\) and \(q\), respectively. The cap \(q+2\)
suffices because for an original count \(a\) and \(0\le j\le\min(2,a)\),
\[
    \min(q,\min(a,q+2)-j)=\min(q,a-j).
\]
For \(a\le q+2\) the inner cap changes nothing, and for \(a>q+2\) both
sides equal \(q\).

\end{samepage}

The original off-path histograms at cap \(q\) determine the rooted
types along the path by the
\hyperref[rule:children]{capped-multiplicity rule}. The
\hyperref[rule:attach]{attachment rule} now gives the rank-\(q\) type
of the whole path with these pieces attached and both endpoints named.
This is the local pair type indexing the original edge table.

For the cost of the data other than the retained family and the permutation
we may take
\begin{equation}\label{eq:budget}
  \begin{aligned}
    c={}&|\Sigma|+k^2\big(T(q,2)+A^2\big)+p+k^2\\
    &+ R A\lceil\log_2(q+3)\rceil+2R\lceil\log_2(A+1)\rceil .
  \end{aligned}
\end{equation}
The first two terms of~\eqref{eq:budget} pay once for the sentence vector
and both complete tables. The remaining terms cover the marks on the
retained vertices (at most \(n+m\) of them),
\(k^2\) same-origin bits per point, the \(R\) capped histograms per vertex
and the two directed lists per retained incidence. Since there are at most
\(dm\) incidences, padding unused fields gives \(c(1+n+dm)\) bits.

The retained subsets of \([n]\) already give the blocks canonical names,
and there are exactly \(r=m-z\) of them. Thus we need only specify an
unordered family of \(r\) blocks. Including the output labels gives the
degree-independent bound
\[
    M=n!\,2^{c(1+n+dm)}\binom Dr .
\]
This implies~\eqref{eq:cost} since the first sum includes \(\binom Dr\)
and the second includes \(1\).
\end{proof}

The distinction between the two bounds concerns lost paths. In \(M\)
the far table is always correct on such pairs by Lemma~\ref{lem:outward}.
With a degree bound, Lemma~\ref{lem:rare} limits the number of possible
errors even without outward transport. The second sum in~\eqref{eq:cost}
allows us to record them explicitly (Appendix~\ref{app:counts}).

In either argument the histograms must refer to the source before
\emph{any} omissions. Erasing one block need not preserve the types that
certified another. Appendix~\ref{app:collision} gives two inputs with
identical retained paths after simultaneous deletions but different
original labeled edge answers.

\section{Counting labeled shadows after pruning}\label{sec:sample}

We need many distinct labeled shadows even after breaking all short
cycles. Deleting blocks may turn different samples into the same family,
so we must bound how many samples yield each shadow. A second difficulty
is that the coloring certifying erasability is known only after the
surviving family has been marked. We shall therefore count monochromatic
blocks in the sample for \emph{all} colorings into the fixed palette
at once.

With the rules, \(b,d\) and the type bounds fixed, let \(g\ge4W+10\) be an
integer girth threshold. For a positive integer \(t\) we use
\[
    m_0=tn,\quad h=\lfloor\sqrt n\rfloor,\quad m=m_0-h,\quad
    \Delta=\lceil\log_2 n\rceil,\quad D=\binom nd .
\]
We assume \(n\ge2da_0\) and \(\Delta\ge d\). Our sample consists of \(m_0\)
independent uniform \(d\)-subsets of \([n]\), with repetitions allowed and
positions distinguished. The estimates for monochromatic blocks and short
cycles use, respectively,
\[
    \pi=(2a_0)^{-d},\qquad
    Z_g=\sum_{j=2}^{\lfloor g/2\rfloor}\big(2td(d-1)\big)^j .
\]

\begin{lemma}[Pruned candidates]\label{lem:prune}
If
\begin{equation}\label{eq:sample}
    a_0^n e^{-\pi tn/8}
    +n\left(\frac{e t d}{\Delta+1}\right)^{\Delta+1}
    +Z_g/h < \frac12,
\end{equation}
then there are at least
\begin{equation}\label{eq:pruned}
    N_*=\frac{D^{m_0}}{2\binom{m_0}h\,m!\,D^h}
\end{equation}
different labeled shadows of families of \(m\) distinct blocks on \([n]\) with incidence girth
\(>g\), maximum incidence degree at most \(\Delta\), and at least
\begin{equation}\label{eq:erasable}
    z=\lfloor\pi tn/2\rfloor-h-K_0 n
\end{equation}
erasable blocks for every marking.
\end{lemma}

\begin{proof}
For a given coloring with at most \(a_0\) colors, a largest cell has size
\(s\ge n/a_0\). Since \(n\ge2da_0\), the probability \(p_*\) that one
sampled block lies in this cell satisfies
\[
    p_*=\prod_{j=0}^{d-1}\frac{s-j}{n-j}\ge(2a_0)^{-d}=\pi .
\]
If \(X\) counts these blocks, Markov's inequality for \(2^{-X}\) and
independence give
\[
  \begin{aligned}
    \Pr(X\le\pi m_0/2)
    &\le 2^{\pi m_0/2}\,\mathbb E[2^{-X}]
    = 2^{\pi m_0/2}(1-p_*/2)^{m_0}\\
    &\le \exp\big(- (1-\ln 2)\pi m_0/2\big)
    \le e^{-\pi m_0/8}.
  \end{aligned}
\]
Here we used \(1-x\le e^{-x}\) and \(\ln 2<3/4\). A union bound over the
\(a_0^n\) colorings gives the first term in~\eqref{eq:sample}.

A given point lies in a sampled block with probability \(d/n\). To have
degree at least \(\delta=\Delta+1\), it must occur in some \(\delta\)
specified positions. The binomial expansion gives, for \(1\le j\le N\),
\begin{equation}\label{eq:binomial}
    \binom Nj(j/N)^j\le(1+j/N)^N\le e^j .
\end{equation}
Thus the probability that any point reaches degree \(\delta\) is at most
\[
    n\binom{m_0}{\delta}(d/n)^\delta\le n(etd/\delta)^\delta ,
\]
with probability zero if \(\delta>m_0\). The block vertices already have
degree \(d\le\Delta\).

For cycle counting, even repeated subsets give distinct position vertices.
A simple cycle of length \(2j\) can be specified by \(j\) distinct points
and \(j\) distinct positions in cyclic order. Each position must contain
two prescribed points, an event of probability \(d(d-1)/(n(n-1))\).
Independence across positions bounds the expected number of such cycles by
\[
    n^j(tn)^j\left(\frac{d(d-1)}{n(n-1)}\right)^j
    \le (2td(d-1))^j .
\]
Summing over \(2\le j\le\lfloor g/2\rfloor\) and applying Markov's inequality
bounds the probability of more than \(h\) short cycles by \(Z_g/h\).

More than half the ordered samples meet all three requirements
by~\eqref{eq:sample}. In each successful sample the least positions
on the short cycles form a set of at most \(h\) positions meeting every
such cycle. We pad this set to size \(h\) in position order and delete
it. Deletion creates no new cycle, and any two equal remaining blocks
would give a four-cycle. Thus the \(m\) survivors are distinct.

An arbitrary assignment of the \(p\) predicates to the points and surviving
blocks induces the coloring~\eqref{eq:colors}. Although computed after
pruning, this coloring was among those tested on the full sample.
At most \(h\) monochromatic positions were deleted and at most \(K_0n\)
surviving blocks can have an exceptional incidence. This leaves at least
the number in~\eqref{eq:erasable} for every marking.

To reconstruct an ordered sample from a surviving family it suffices
to specify the deletion positions, the order of the survivors and the
values at the deleted positions. Each family thus has at most
\(\binom{m_0}h m!D^h\) preimages among the more than \(D^{m_0}/2\)
successful samples. Division gives~\eqref{eq:pruned}, since each labeled
shadow determines its blocks by Section~\ref{sec:stable}.
\end{proof}

\section{Strict finite separation and diagonalization}\label{sec:diagonal}

When choosing \(G_i\) we must prevent each of the first \(i\) triples
of rules and thresholds from recovering it from \emph{any} term of the
sequence. Earlier terms can be excluded by size. For the current order
and for all future terms we shall count two sets of forbidden outputs on
the same label set.

We enumerate triples \((S,U,b)\) effectively by running through finite
vocabularies, formulas and positive integers in the format of
Section~\ref{sec:copy}, symmetrizing the edge tests syntactically.
We allow loops in the intermediate graph, including the case in which
all diagonal bits are zero. A single triple \((S_i,U_i,b_i)\) suffices
for the first \(i\) entries. Its threshold and its two copying factors
\(k_i,\ell_i\) are the respective maxima. After renaming the marks apart,
extra unary predicates constant on a nonempty input can select any one
of the formula lists, leaving unused slots unselected. The empty input
gives only the empty output. The two rules may even select different
lists, since we need only cover the union of the proposed images.
For each threshold \(b\) among the first \(i\) we have
\(\mathcal B_b\subseteq\mathcal B_{b_i}\).

We suppress the index \(i\) on the rules and their parameters.
We choose the rank bound for the combined composition to dominate those
of the first \(i\) individual compositions. Since the locality radii
increase with rank, the resulting girth threshold dominates each
individual threshold, so for any fixed pair Lemma~\ref{lem:forest}
applies to all subsequent sources with that pair's own constant \(H_0\).
The composition fixes \(P=k\ell\), the constants \(H_0,s\) in the
forest count and the function \(g_i^{\mathrm{later}}\) of
Section~\ref{sec:forest}. Once \(d\ge\max(4,2b)\) is fixed, we have all
the constants for the first rule as well. The incidence girth must exceed
an integer \(g\) at least as large as each of
\[
    4W+10,\qquad i,\qquad
    g_j^{\mathrm{later}}(n_j)\quad(j<i).
\]
Only earlier orders occur here. Thus we know \(g\) before choosing the
density \(t\), and we shall know \(t\) before choosing the order \(n\).

\subsection{What an omitted block saves}

It will suffice to have \(n\) erasable blocks, whatever the marking.
To obtain this many from Lemma~\ref{lem:prune}, we take \(t\) to be a
multiple of \(8(2a_0)^d\) large enough that
\[
    \pi t/8\ge \lceil\log_2 a_0\rceil+1,
    \qquad \rho=\pi t/2-K_0\ge2 .
\]
For \(n=2^w\) with \(w\ge4\) even, the sampling parameters are then
\[
    h=\sqrt n,\quad \Delta=w,\quad m=tn-h,\quad
    z=\rho n-h\ge n,\quad r=m-z=(t-\rho)n .
\]
In particular \(0<z<m\). As \(w\) increases, the first term
of~\eqref{eq:sample} is at most \(2^{-n}\), the second is at most
\(n4^{-(w+1)}\) once \(w+1\ge12td\), and \(Z_g/h\) tends to zero.
Thus all sufficiently large even \(w\) give at least
\(N_*=D^m/(2\binom{tn}{h}m!)\) eligible labeled shadows on \([n]\).

Two sets of labeled graphs on \([n]\) must be avoided. The first consists
of all outputs of \(U\) on graphs in \(\mathcal B_b\) obtained by applying
\(S\) to \emph{any} eligible shadow of this order. The second is the list
of Lemma~\ref{lem:effective} for the composition, covering every incidence
source of girth \(>g_i^{\mathrm{later}}(n)\) without a restriction on the
intermediate graph. The proofs of Lemmas~\ref{lem:decode}
and~\ref{lem:effective} give the respective bounds
\[
    M=n!\,2^{c(1+n+dm)}\binom Dr,\qquad
    M_{\mathrm{later}}=n!\,2^{H_0n+P^2T(s,2)} .
\]
Here \(T(s,2)\) bounds the number of pair types in the vocabulary of
the composition. Apart from a permutation of the labels, the forest
description costs only \(O(n)\) bits. The same holds for the current
description once its retained family is given. Since \(m\le tn\) and
\(r\le m\le D\), we obtain
\[
    M+M_{\mathrm{later}}\le 2n!\,2^{\gamma n}\binom Dr,\qquad
    \gamma=\max\{c(2+dt),\,H_0+P^2T(s,2)\}.
\]

The \(m!\) in the denominator of \(N_*\) forgets the order of the surviving
blocks. The retained blocks, too, form an unordered family, so the \(r!\)
in \(\binom Dr\) cancels all but \(z\) factors of \(m!\). In particular,
\[
    m!\binom Dr\le D^r\frac{m!}{r!}\le D^r(tn)^z .
\]
Each omission therefore saves a factor of at least \(D/(tn)\), worth
\((d-1)\log_2 n+O(1)\) bits. Even \(n\) omissions more than pay for the
single permutation of the labels. Indeed, \(D\ge(n/d)^d\) by the product
formula for \(\binom nd\), so \(D/(tn)\ge1\) for large \(n\). Using
\(z\ge n\), \(\binom{tn}{h}\le2^{tn}\) and \(n!\le n^n\), we obtain
\[
    \frac{N_*}{M+M_{\mathrm{later}}}
    \ \ge\ \frac{(D/(tn))^z}{4\binom{tn}{h}\,n!\,2^{\gamma n}}
    \ \ge\ \frac14
       \left(\frac{n^{d-2}}{2^{t+\gamma}t d^d}\right)^n .
\]
Since \(d\ge4\) and \(\gamma\) is fixed before \(n\), the last expression
tends to infinity. Hence for every sufficiently large even \(w\) the
eligible shadows outnumber the two forbidden sets together.

\subsection{Choosing the sequence}

We can thus take \(n_i=n\) larger than \(k\ell\) times every earlier
order and still find an eligible shadow outside both forbidden sets.
The search is effective. The sampling estimates hold as soon as
\(n\ge2da_0\), \(w+1\ge12td\) and \(h>4Z_g\), and we can test
\(N_*>M+M_{\mathrm{later}}\) by rational arithmetic, using recursive
upper bounds for the sentence counts. For definiteness we take the least
admissible multiple \(t\) and then the least even \(w\ge4\) under the
stronger tests
\eqref{eq:choose-t}--\eqref{eq:errors} in Appendix~\ref{app:counts}.
These guarantee separation even with the correction list of~\eqref{eq:cost}
and the larger bound in Lemma~\ref{lem:effective}.

Eligibility and the first exclusion can be decided by enumerating block
families, marks and selections. The second list is computable despite
the unbounded orders of the sources it covers. Among the eligible
shadows outside both sets we let \(G_i\) be the one with
lexicographically first adjacency string.

Both exclusions apply up to isomorphism. Relabeling an input transports
all its marks and choices, and both sets include all output labelings.
If \(j<i\), even both copying steps on \(G_j\) supply fewer than \(n_i\)
vertices. If \(j=i\), the first exclusion applies because \(G_i\) itself
is eligible. If \(j>i\), the girth required at index \(j\) exceeds
\(g_i^{\mathrm{later}}(n_i)\), so the second exclusion applies.

Consequently no source yields \(G_i\) through the triple in position
\(i_0\) once \(i\ge i_0\). This gives finite intersection
and~\eqref{eq:miss}. The orders strictly increase, and the incidence
girths tend to infinity since \(g\ge i\).

Let \(\mathcal C\) be the hereditary closure of \(\mathcal C_0\).
It contains \(\mathcal C_0\) and is transducible from it by a single
selection mark. Thus the two classes are transduction-equivalent, have the
same principal property and are both monadically stable by
Proposition~\ref{prop:stable} and composition. Any pair violating
\eqref{eq:miss} on \(\mathcal C\) would violate it on \(\mathcal C_0\)
after prepending that selection to \(S\). The upper height bound and the
exclusion of the order-three co-matching pass to induced subgraphs.
The same selection gives the one-way incidence representation for
\(\mathcal C\).

\subsection{The order on infinite subsequences}

For different indices the argument gave more than finite intersection.
Neither the size bound on earlier sources nor the exclusion of later ones
used sparsity of the intermediate graph. This additional fact lets us
compare subsequences even under a single unrestricted transduction.

\begin{corollary}\label{cor:subsequences}
For infinite sets \(I,J\) of positive integers put
\(\mathcal C_I=\{G_i:i\in I\}\). No \(\mathcal C_I\) is transduction-equivalent
to a weakly sparse class, and
\[
    \mathcal C_I\preceq\mathcal C_J
    \quad\Longleftrightarrow\quad I\setminus J\text{ is finite}.
\]
Both assertions hold for their hereditary closures as well.
\end{corollary}

\begin{proof}
A weakly sparse equivalence for an infinite subsequence would recover
infinitely many members of \(\mathcal C_0\) through the same two rules
and threshold, contrary to Theorem~\ref{thm:main}(3).

For a fixed transduction \(T\), let \(i_0\) be the position of the triple
consisting of the identity, \(T\) and threshold one. Although the identity
need not meet this threshold, the two exclusions for different indices
give
\[
   i\ge i_0,\quad j\ne i
   \qquad\Longrightarrow\qquad G_i\notin T(\{G_j\}).
\]
Hence a transduction witnessing \(\mathcal C_I\preceq\mathcal C_J\)
forces every sufficiently large \(i\in I\) to belong to \(J\).
Conversely, if \(I\setminus J\) is finite, we can combine the identity
with one rule for each exceptional target. Every fixed graph can be
produced from a sufficiently large member of \(\mathcal C_J\) by marking
its vertices individually and prescribing the edges between marks.
Induced selection makes each subsequence equivalent to its hereditary
closure, giving both assertions for the closures as well.
\end{proof}

\section{The height boundary}\label{sec:height}

\begin{samepage}
The short-cycle argument bounds the height of our shadows by three,
and Figure~\ref{fig:blocks} shows how this bound is attained. The cross
adjacencies of rows \(0,2,7\) and columns \(4,3,1\) are
\[
 \begin{array}{c|ccc}
       &4&3&1\\ \hline
     0 &1&1&1\\
     2 &0&1&1\\
     7 &0&0&1
 \end{array}\,.
\]
Of the six points, four lie in the central clique. The only neighbor
of \(4\) in that clique is \(0\), and the only neighbor of \(7\) there
is \(1\). This gives the zeros at \((2,4)\) and \((7,3)\). The last
zero comes from \(4\) and \(7\) lying in different branches.

\end{samepage}

In any shadow of incidence girth \(>8\), let \(x,y,w,z\) be four different
points of a block and suppose \(x,y\) have respective neighbors \(a,c\)
outside it. By the triangle observation each outside neighbor sees just
its own attachment on the block, so \(a\ne c\). An edge \(ac\) would put
the four-cycle \(a,x,y,c\) on the block of \(xy\), which is impossible.
Thus rows \(x,w,c\) and columns \(a,z,y\) give precisely the displayed matrix.

This configuration is unavoidable in each chosen shadow. Indeed, \(d\ge4\)
and \(m>z\ge n\) by the choice in Section~\ref{sec:diagonal}. If every
block had at most one point belonging to another block, counting private
points would give \(n\ge(d-1)m\). Hence some block has two points on
other blocks, each with an outside neighbor by uniqueness of edge supports.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Section~\ref{sec:diagonal} gives the computable sequence, finite intersection
and both failures of coverage. Its incidence girths tend to infinity, so
Proposition~\ref{prop:stable} gives stability and the nowhere dense host.
The common-block formula, with induced selection for the hereditary closure,
gives the one-way representation. Section~\ref{sec:stable} excludes half-graphs
of order four and co-matchings of order three, and the preceding argument
attains height three in each chosen graph. Both classes therefore satisfy
condition~1 of the conjecture in Section~\ref{sec:reduction} for the
property~\eqref{eq:property} and fail condition~2.
\end{proof}

\subsection{Neighborhoods at height two}

At height two a sparse representative exists even for graphs with no
given incidence representation. For a bipartite relation of height at
most two, merging equal rows and equal columns leaves every component
containing a four-cycle complete bipartite minus a matching
\cite[Section~8, \emph{Twin reduction at height two}]{PW}. It is tempting
to apply this result to the bipartite double cover of a simple graph.

The five-vertex house shows what goes wrong. Its edges are those of the
cycle \(u,x,v,y,u\) together with \(uw\) and \(yw\). On rows \(u,v,w\)
and columns \(w,x,y\) the adjacency matrix reads \(111,011,001\).
In the double cover the two occurrences of \(w\) are distinct, giving a
half-graph of order three. No two rows or columns of the full matrix
are equal, so merging them would change nothing. The house itself has
too few vertices for this half-graph. We work directly in the original
graph, starting from a larger biclique and allowing edges within both
sides.

Two vertices are \emph{twins} if every other vertex has the same adjacency
to both. For distinct vertices this FO condition says exactly that their
transposition is an automorphism. Conjugating one such transposition by
another proves transitivity. Each twin class induces a clique or an
independent set and has uniform adjacency to each other class.

\begin{lemma}\label{lem:nearcomplete}
Let \(G\) have height at most two. Suppose disjoint sets \(A,B\) are completely
joined and no two vertices within either set are twins in \(G\),
with \(|A|\ge3\) and \(|B|\ge4\). Every vertex \(v\) with a neighbor in \(B\)
misses at most one vertex of \(B\setminus\{v\}\).
\end{lemma}

\begin{proof}
A vertex distinguishing two members of \(B\) may itself lie in \(B\).
To leave room for such witnesses, we work first with an arbitrary subset
\(Y\subseteq B\). For \(v\notin Y\) with both a neighbor and a nonneighbor
in \(Y\), let \(D_v=Y\setminus N(v)\). We claim that any two such sets
are equal or disjoint.

If \(D_v,D_w\) overlap and differ, we may interchange \(v,w\) so that
there are \(y_0\in D_v\cap D_w\) and \(y_1\in D_w\setminus D_v\).
Both \(v,w\) lie outside \(A\), since each misses \(y_0\). The key
restriction is that \emph{only these two vertices can distinguish
members of \(A\)}.

Indeed, suppose \(p\notin\{v,w,a,a'\}\) sees \(a\in A\) and misses
\(a'\in A\). As all of \(B\) is joined to \(A\), such a witness lies
outside \(B\). If \(v\) missed \(p\), rows
\(a,a',v\) on columns \(p,y_0,y_1\) would read \(111,011,001\).
Thus \(v\) sees \(p\), and so does \(w\) by the same argument with a
neighbor of \(w\) in \(Y\) in place of \(y_1\). But now rows \(a,v,w\)
on columns \(y_0,y_1,p\) give the same forbidden matrix.

\begin{samepage}
Since no two vertices of \(A\) are twins in \(G\), their patterns of
adjacency to \(v,w\) must all be distinct. We denote the vertex of
pattern \(ij\), when present, by \(a_{ij}\). If both \(11\) and \(00\)
occur, any third pattern supplies the middle row of a half-graph of order
three. The rows and columns, in order, are
\[
  \begin{array}{c|cc}
    \text{third pattern} & \text{rows} & \text{columns}\\ \hline
    10 & (a_{11},a_{10},a_{00}) & (w,v,y_0)\\
    01 & (a_{11},a_{01},a_{00}) & (v,w,y_0)
  \end{array}
\]
since every vertex of \(A\) sees \(y_0\). In particular the claim holds
whenever the first side has size at least four, for then the four possible
patterns must all occur. This argument uses no lower bound on the size of
the second side.

\end{samepage}

There remain two possible triples of patterns on \(A\). In both,
\(v,w\) lie outside \(B\) as well, since otherwise one bit would be constant.

\emph{Patterns \(00,10,01\).} We can now interchange the sides,
since the preceding argument placed no size restriction on the second.
On \(A\) the missed sets are
\[
  \begin{aligned}
     A\setminus N(v)&=\{a_{00},a_{01}\},\\
     A\setminus N(w)&=\{a_{00},a_{10}\}.
  \end{aligned}
\]
They overlap and differ, contradicting the case just proved with \(B\)
as the first side, since \(|B|\ge4\).

\begin{samepage}
\emph{Patterns \(11,10,01\).} No member of \(A\) distinguishes the other
two, so \(G[A]\) is complete or edgeless. For each possibility the rows
and columns listed below again give \(111,011,001\).
\[
  \begin{array}{l|cc}
    \text{case} & \text{rows} & \text{columns}\\ \hline
    G[A]\text{ complete} & (a_{11},a_{10},y_0) & (w,v,a_{01})\\
    G[A]\text{ edgeless},\ vw\notin E(G)
        & (a_{11},a_{10},v) & (w,y_0,y_1)\\
    G[A]\text{ edgeless},\ vw\in E(G)
        & (y_1,w,a_{11}) & (a_{10},a_{01},v)
  \end{array}
\]
Since \(v,w\) are outside \(A\cup B\), each line uses six distinct
vertices and gives the required contradiction.

\end{samepage}

To apply the claim we must leave room for a witness. Suppose \(v\)
has a neighbor in \(B\) and misses two distinct members \(c,d\) of
\(B\setminus\{v\}\). Since \(c,d\) are not twins, some
\(w\notin\{c,d\}\) sees \(c\) and misses \(d\), after relabeling. In
particular \(w\ne v\). If \(v\) still had a neighbor in
\(Y=B\setminus\{v,w\}\), then \(D_v\) would contain both \(c,d\) and
\(D_w\) just \(d\) of the two, contrary to the claim.

It follows that \(w\) is the sole neighbor of \(v\) in \(B\). But the
same argument applies to \emph{every} missed pair and every witness
distinguishing it. Thus the single bit of adjacency to \(w\) must
distinguish all the missed vertices. There are exactly two, so
\(|B|\ge4\) forces \(v\in B\) and \(B=\{v,w,c,d\}\).

To rule out this last configuration, let \(a,a'\in A\) have a distinguishing
witness \(p\notin\{a,a'\}\) seeing just \(a\) of the two. It lies outside \(B\).
The rows \(a,a',v\) on \(p,d,w\) force \(vp\), and \(a,a',w\) on \(p,d,c\)
force \(wp\), since either missing edge would complete the forbidden
matrix. But then rows \(a,w,v\) on \(d,c,p\) form a half-graph of order
three.
\end{proof}

The hypothesis \(|B|\ge4\) is sharp for Lemma~\ref{lem:nearcomplete}.
To see this, partition a six-clique into three pairs and add adjacent
vertices \(v,w\) seeing respectively just the first and just the second
pair in the clique. With one member of each pair on each side, the three
vertices within either side are distinguished, but \(v\) misses two on
the second side. In a half-graph of order three, a last row in the clique
would have to miss both \(v,w\), which have no common neighbor to serve
as the first row. The same reasoning applies to the first column.
Yet \(v,w\) cannot be the last row and first column since they are adjacent.

\subsection{A reversible encoding of the dense components}

The last example uses twins across the two sides. It therefore gives no
lower bound on the biclique parameter once we keep just one representative
of each twin class. In the resulting graph, Lemma~\ref{lem:nearcomplete}
will allow us to recover every component containing \(K_{4,4}\) from a
star and a matching, with finitely many unary marks.

\begin{theorem}\label{thm:two}
Every class of simple graphs of height at most two is transduction-equivalent
to a subclass of \(\mathcal B_4\) by rules without copying.
\end{theorem}

\begin{proof}
For a graph \(G\) of the class let \(Q\) be the graph induced by one
representative of each twin class. We first show that every component of
\(Q\) containing \(K_{4,4}\) is a clique or a complete bipartite graph,
in either case with at most a matching removed. Throughout this argument
we test whether two representatives are twins in \(G\). A witness
distinguishing them may have been discarded in forming \(Q\).

The distinction between the two kinds of components can be read off
from any biclique of order four in \(Q\), with sides \(A,B\). It depends
only on whether either side contains an edge.

\emph{Both sides independent.}
Let \(X\) consist of the vertices of \(Q\) with a neighbor in \(B\),
and \(Y\) of those with a neighbor in \(A\). Thus \(A\subseteq X\) and
\(B\subseteq Y\). We show that the bipartition of the biclique extends
to its component.

For \(x\in X\setminus A\), independence gives \(x\notin B\), so
Lemma~\ref{lem:nearcomplete} gives \(|B\cap N(x)|\ge3\).
The sets \(B\cap N(x)\) and \(A\cup\{x\}\) are completely joined.
By another application of the lemma, every neighbor of \(x\) in \(Q\)
sees a member of \(A\) and hence lies outside \(A\) by independence.
It follows that \(x\notin Y\) and all its neighbors lie in \(Y\).
For \(x\in A\) both conclusions follow directly from the definitions.
Exchanging the sides shows that every neighbor of a vertex of \(Y\)
lies in \(X\). Hence \(X,Y\) partition the component into independent sets.

If some \(x\in X\) misses distinct \(y,z\in Y\), then \(y,z\) cannot
have three common neighbors in \(A\). Otherwise those three and
\(B\cup\{y,z\}\) would give two sides to which the lemma applies at \(x\).
Since each of \(y,z\) sees at least three of the four vertices of \(A\),
they must miss one each, and these missed vertices differ. In particular
\(y,z\notin B\). There are thus \(a\in A\) seeing both, \(a'\in A\)
seeing only \(y\), and \(b\in B\) seeing \(x\). The rows \(a,a',x\)
are distinct and give a three-ladder against \(z,y,b\), a contradiction.
By symmetry the missing cross edges form a matching.

\emph{An edge within a side.}
Suppose, by symmetry, that \(B\) contains an edge. By the lemma every
nonisolated vertex of \(G[B]\) has at least two neighbors there. Thus
\(B\) induces either a triangle and an isolated vertex or a four-clique
minus a matching. In both cases some twins \(b,b'\) in \(G[B]\) have
a common neighbor \(q\in B\). They represent different twin classes of
\(G\), so some \(p\notin A\cup B\) distinguishes them. We may suppose
that \(p\) sees \(b\) and misses \(b'\).

If \(a\) were isolated inside \(A\), then for any other \(a'\in A\) the
rows \(b,b',a\) against \(p,a',q\) would force \(ap\). But \(p\) sees at
least three vertices of \(B\), so the lemma applies to
\(B\cap N(p),A\cup\{p\}\) at \(a\), which misses all three other vertices
of \(A\). This application is valid even if \(p\notin Q\), since \(b'\)
distinguishes \(p\) from every member of \(A\). Thus \(A\) has no isolated
vertex. In particular it contains an edge, so the same argument with the
sides exchanged rules out an isolated vertex in \(B\).

Consequently \(Q_0=A\cup B\) induces an eight-clique minus a matching.
To extend this description to the component, we need the freedom to
change the sides of the biclique. We partition \(Q_0\) into pairs
\(P_1,P_2,P_3,P_4\), putting the ends of each missing edge in the same
pair. Every union of two pairs is completely joined to its complement
in \(Q_0\).

Suppose \(x\in V(Q)\setminus Q_0\) has a neighbor in \(P_i\).
For each \(j\ne i\) the lemma gives \(x\) at least three neighbors in
\(P_i\cup P_j\), and hence a neighbor in \(P_j\). The lemma now applies
to every union of two pairs. Since any two vertices of \(Q_0\) lie in
some such union, \(x\) misses at most one vertex of \(Q_0\).

To propagate this property along paths, observe that three neighbors
of \(x\) in \(B\) are completely joined to \(A\cup\{x\}\). By the lemma
every neighbor of \(x\) in \(Q\) therefore sees a member of \(A\).
Induction on distance from \(Q_0\) shows that every vertex of the
component outside \(Q_0\) has a neighbor in \(Q_0\) and misses at most
one of its vertices.

Finally, suppose a vertex \(x\) of the component misses two other vertices
\(y,z\) there. Each of \(y,z\) sees at least three whole pairs, excluding
its own pair if it lies in \(Q_0\). Thus there are distinct \(i,j\) for
which both see all of \(P_i\) and \(P_j\). The two sides
\[
    A'=P_i\cup P_j,\qquad
    B'=(Q_0\setminus A')\cup\{y,z\}
\]
are disjoint and completely joined. Both have at least four vertices,
all representatives of distinct twin classes in \(G\). Whether \(x\) lies
inside or outside \(Q_0\), it has a neighbor among the four vertices of
\(Q_0\setminus A'\). Lemma~\ref{lem:nearcomplete} applied at \(x\) now
forbids the two misses in \(B'\). The missing edges of the component
therefore form a matching.

\emph{Encoding and decoding.}
Now that the missing pairs form a matching in either case, we can record
them as edges and use a star to identify the component. Unary marks
indicate the representatives, membership in a component just classified,
its kind, the sides in the bipartite case and one hub in each such
component. For two representatives marked as belonging to components
of these kinds, membership in the same component is equivalent to
distance at most three inside \(Q\).
In the bipartite case two vertices on the same side have a common neighbor,
and a missing cross pair has a three-edge path since both sides have at
least four vertices. In the clique case two nonadjacent vertices have a
common neighbor.

The forward rule replaces each marked component by the star at its hub
together with the matching of missing pairs between nonhubs. In the
bipartite case only cross pairs count as missing. The other components of
\(Q\) remain unchanged, and each nonrepresentative becomes a leaf at its
representative. All these operations are FO with the given marks. A star
with a matching on its leaves has no four-cycle, the unchanged components
exclude \(K_{4,4}\), and attaching leaves preserves this exclusion.

For the inverse rule we supply the marks again. Among the representatives
of a marked component, each nonhub belongs to the star of its unique
adjacent hub. Edges between nonhubs of that star specify the missing
pairs. Since the star uses every pair incident with the hub, a missing
pair at the hub is invisible. One additional bit marks its partner in
such a pair, if any. The kind and side marks now determine the original
component, and elsewhere the edges of \(Q\) are read directly.

It remains to restore the twin classes. Each representative owns itself
and each attached leaf has its unique representative as owner. For two
distinct vertices with different owners the decoder uses the recovered
adjacency of the owners. For equal owners a further bit indicates whether
the twin class induces a clique. The palette is fixed and finite, and the
encodings obtained from valid choices form the required intermediate class.
\end{proof}

\subsection{A smaller threshold for incidence shadows}

For the shadows in our construction there is a more direct reason why
large cliques simplify at height two. Every four-cycle lies on a block,
and the configuration in Figure~\ref{fig:blocks} limits the number of
points on that block that can have neighbors outside it.

\begin{proposition}\label{prop:lower}
Let \(\mathcal A\) be any class of induced subgraphs of shadows of incidence girth greater
than eight. If its graphs have height at most two, \(\mathcal A\) is transduction-equivalent
to a subclass of \(\mathcal B_2\) by rules without copying.
\end{proposition}

\begin{proof}
Intersecting each block with the selected points preserves the triangle
and four-cycle assertions. In a block still containing at least four points,
at most one point has an outside neighbor, by the three-ladder construction
at the start of this section. All the other points of the block have the
same closed neighborhood.

A unary mark selects one representative per class of equal closed
neighborhoods. The forward rule retains edges between representatives
and joins each nonrepresentative only to its representative. Equality of
closed neighborhoods is FO, by universally comparing \(z=x\lor E(z,x)\)
with \(z=y\lor E(z,y)\). A four-cycle in the result could use no leaf,
so its four representatives would lie on one block. Such a block has at
most two representatives, a contradiction.

With the representatives marked again, each vertex has a definable owner,
itself if marked and its unique neighbor otherwise. Distinct vertices were
adjacent precisely when their owners agree or are adjacent in the encoding,
by equality of closed neighborhoods. Restricting the intermediate class
to valid choices gives both directions without copying.
\end{proof}

Thus three is the least height permitting failure of weakly sparse
equivalence. For the lower-height shadows the threshold \(b=2\) is also
best possible. Consecutive points in chains of three-point blocks give
paths of unbounded order, all of height at most two since they have no
four-cycle. A fixed rule on edgeless graphs cannot produce these paths.
Among sufficiently many output vertices three have the same tag and
the same origin marks, including all selection bits. Cycling their three
distinct origins induces an automorphism of order three on the output,
whereas a path has at most two automorphisms. This rules out \(b=1\)
even for this subclass.

\appendix
\section{Transduction conventions and scope}\label{app:quantifiers}

The distinction in Section~\ref{sec:intro} concerns what we ask of the host
class. The one-way questions in \cite[Conjectures~2 and~6]{MSlics}
(\cite[Conjectures~1.2 and~1.6]{MSpre}) allow a host chosen without the
inheritance requirement, as do the FO result of \cite[Theorem~1]{PW} and
the EP characterization stated in \cite[Theorem~1.1]{existential}.
Our incidence graphs give both representations directly, including the
reflexive case of Corollary~\ref{cor:ep}.

M\"ahlmann and Siebertz~\cite{MSlics} describe unary coloring, an edge
formula and induced selection. The simple interpretation of
\cite[Section~2]{MSpre} has one variable per vertex. These definitions
do not specify copying, and the general graph convention allows loops.
Copying is explicit in \cite[Section~3]{BNOS}. The principal property
\eqref{eq:property} works in each convention separately, as well as in
the common format of Section~\ref{sec:copy}. In the universe allowing
loops we retain the diagonal bits. The original witnesses remain simple.

Allowing pairs modulo a definable equivalence relation would change the
answer for this witness. As Figure~\ref{fig:blocks} suggests, \((x,x)\)
can name a point and an ordered edge \((x,y)\) can name a block.
Equality of the sets \(\{x,y\}\cup(N(x)\cap N(y))\) is FO definable on
block names, as is point membership. The quotient thus recovers incidence.
On an induced subgraph it retains exactly the block traces of size at least
two, which still suffice for the common-block decoder.

The order of selection matters even without copying. On a three-vertex
path, defining edges by a common neighbor and then selecting the ends
leaves an edge whose witness has disappeared. A first-rule quantifier can
therefore use vertices outside the selected domain. A second-rule quantifier
ranges only over retained first slots. Its marks may be chosen after seeing
the entire intermediate graph, as allowed in Section~\ref{sec:copy}.

Finally, the two rules and \(b\) are fixed across the class. Restricting
attention to \(b=2\) would test only one threshold. The construction
allows \(d\) to depend on \(b\) so that two disjoint groups of \(b\) arms
are available even for identical roles and tags. At \(b=1\) only edges
between distinct vertices are prohibited. The additional requirement
\(d\ge4\) in Section~\ref{sec:diagonal} serves to attain height three.

\section{Why reconstruction needs the original data}\label{app:records}

Three examples distinguish information about the entire source, multiplicities
at a single vertex, and branch types lost when several blocks are omitted at
once. In each example the ambiguity concerns a shortened description.

\subsection{A sentence outside the selected balls}

On two selected isolated points consider the edge test asking whether
there are two red vertices at mutual distance greater than two. With one
or two red isolated vertices in separate components outside the selection,
the selected balls agree at every finite radius, yet the answer changes.
The condition is a basic local sentence of radius one. Clone links and
repeated output origins do not remove the ambiguity.

In the finite forest test of Appendix~\ref{app:finite}, terminals at
three points of a chain of blocks are accompanied by an isolated
terminal, and several output slots share an origin. For each of two
labelings, the local record admits two different edge sets, distinguished
by the existence of two distant red points. In the packing argument of
Lemma~\ref{lem:local}, once the first red witness has been added to the
tuple, the near packing has size one and the query for a second
occurrence distinguishes the two cases.

\subsection{Two subtractions at one vertex}

The cap in Section~\ref{sec:decode} is sharp even on a star. Suppose
the two neighbors of its center on a path have the same type. For
\(q\ge1\), stars with \(q+1\) and \(q+2\) such neighbors agree at cap
\(q+1\). Once the two specified neighbors are excluded, a rank-\(q\)
test for \(q\) distinct remaining children of that color separates them.
The directed child types identify which entries to subtract at the
required depth. The point coloring in~\eqref{eq:colors} needs only
one extra unit in the cap because it removes a single nonexceptional
incidence.

\subsection{A collision after simultaneous deletions}\label{app:collision}

Here two labeled inputs agree even on the retained paths and all ambient
sentences. For \(b=2,d=4\), let the first rule select every point of a
marked shadow. Its edges are the red--yellow adjacent pairs in which the
red endpoint has another red neighbor. This symmetric test gives a matching
in the following example. The parameters \(W,u\) are those of
Section~\ref{sec:erase} for this rule and palette.

Let \(A\) be a finite incidence tree rooted at a red point \(x\). Its
pure blocks have four red points and extend to even depth \(W+4\).
Every nonboundary point has \(u+1\) incident pure blocks, counting the
parent block when present. Each red point, including each boundary point,
also has one block with three private leaves, one yellow and two of a third
color. All extra marks are constant. At each point of a pure block
containing \(x\), the \(u+1\) pure directions have identical marked child
trees to depth \(W-2\), and the extra direction is the same at all these
points. The boundary is beyond this depth. Hence all pure blocks at \(x\)
are erasable in \(A\).

Let \(A^-\) lack just these pure blocks, retaining every point. The path from
\(x\) to its yellow leaf survives, but the edge test changes because \(x\)
has lost all its red neighbors. On two fixed disjoint point sets of equal
size, the inputs \((A,A^-)\) and \((A^-,A)\) are isomorphic by exchange,
so their ambient sentence values agree. Omitting the pure blocks at the
intact root in each input gives identical labeled families. The point
marks and same-origin bits agree as well. Nevertheless the labeled matching
edge at each root differs between the original inputs. Their original
incident histograms distinguish the roots, as required in
Section~\ref{sec:decode}.

With two copies the same test within each tag and no cross-tag edges
give two disjoint edges for each original matching edge. For the rank-two
pullback, Lemma~\ref{lem:local} gives \(R=77\) and \(q=64\), hence
\(L=155\), \(v=298\) and \(u=299\). The finite calculation thus omits
all \(300\) pure blocks at the intact root together.

\section{Supplementary counting arguments}\label{app:counts}

The permutation of the output labels in Section~\ref{sec:diagonal}
accounts for the leading term in the forest bound of
Lemma~\ref{lem:forest}. This cost is unavoidable.
Incidence trees built from a chain of overlapping three-point blocks yield
the \(n\)-vertex path by selecting the consecutive path points. For \(n\ge2\)
only reversal exchanges the ends, so one fixed rule gives \(n!/2\) labeled
outputs. Thus no bound of the form \(2^{O(n)}\) is possible. In the
upper bound the order of first visits, with ties broken by tag, already
orders the occupied slots, so one permutation suffices.

For the lower count, exact unbounded multiplicities in the point colors
could make \(a_0\) depend on degree, so the probability floor
\((2a_0)^{-d}\) might change after choosing \(t\). Capping the counts
fixes the palette first. The union over \emph{all} colorings in
Lemma~\ref{lem:prune} then permits both the pruning and the subsequent
choice of marks to influence the coloring. The price of passing from
ordered samples to distinct labeled families is the full preimage factor
in~\eqref{eq:pruned}.

\subsection{Counting corrections to the far prediction}

There is a second way to reconstruct the first image in
Lemma~\ref{lem:decode} if we have a degree bound. For every selected pair
of distinct origins with a lost short path, the true answer is zero by
Lemma~\ref{lem:transport}. Without appealing to Lemma~\ref{lem:outward},
we can list just those pairs for which the far table predicts one.
Lemma~\ref{lem:rare} bounds their number by \(J\). A canonical orientation
of each unordered pair gives at most \((kn)^2\) possible positions,
accounting for the second sum in~\eqref{eq:cost}. The first sum allows
all retained sizes up to \(r=m-z\). For \(2r\le D\) its last term is
largest. Writing the corrections in increasing order and padding with
blanks gives the comparison
\[
    F(n,m,z)\le M(r+1)(1+k^2n^2)^J .
\]

Here rarity depends on selection. For instance, with \(b=2\) and one
tag, suppose more than \(4B_L\) isolated points have identical marks
apart from selection.
A constant-true off-diagonal test with just two points selected gives
only one edge. Without the selection bit we would count a single frequent
type with a true far cell and incorrectly infer a biclique. With the bit,
only two occurrences are eligible. The factor \(B_L^2 k^2\)
in~\eqref{eq:rare} allows for both the rare origins and their possible
close partners, with both tags varying. Distinct tags at the same origin
require separate treatment. For instance, joining just the two copies
of each point produces a matching even over an independent set.

A five-point example illustrates the limit of a coarse far prediction.
Four red points form a clique and a fifth red point is isolated.
Nonadjacency on distinct red points gives a star, hence no \(K_{2,2}\).
If we omit the clique block and use only a constant red--red far answer
of one, we err on all six pairs inside the clique. The incidences to that
block are exceptional, so Lemma~\ref{lem:outward} does not apply.

\subsection{Finite separation with the larger bounds}

Even if we allow all the corrections above and replace \(M_{\mathrm{later}}\)
by the upper bound in the statement of Lemma~\ref{lem:effective}, the
eligible shadows still outnumber both sets together. We give explicit
integer tests for the stronger inequality~\eqref{eq:strict}. The degree
bound makes \(J\) at most a fixed power of \(\log_2 n\) up to a constant,
so the list of corrections costs only \(o(n)\) bits.

For the combined triple at index \(i\) in Section~\ref{sec:diagonal}
let \(C=C_i^*\) be the coefficient in Lemma~\ref{lem:effective}.
In units of \(n\log_2 n\) the two margins we need are
\[
    (d-1)\rho-1\qquad\text{and}\qquad (d-1)t-C .
\]
The first compares the saving from \(\rho n-h\) omissions with the label
permutation. The second compares the entire supply of shadows with the
larger list for future sources. Since \(\pi,K_0,C\) are already fixed,
both margins grow with \(t\).

With \(\lambda(x)=\lceil\log_2 x\rceil\) for \(x>0\), we take \(t\)
to be a multiple of \(8(2a_0)^d\) large enough that
\begin{equation}\label{eq:choose-t}
    \pi t/8\ge\lambda(a_0)+1,\qquad
    \rho=\pi t/2-K_0\ge2,\qquad (d-1)t>C+1.
\end{equation}
The divisibility condition and \(\pi\le1\) make both \(\rho\) and
\(\tau=t-\rho\) positive integers. Choosing \(n=2^w\) with \(w\ge4\)
even also removes the rounding in \(h\) and \(\Delta\), giving
\[
    h=2^{w/2},\quad \Delta=w,\quad z=\rho n-h,\quad m-z=\tau n .
\]
In particular \(0<z<m\). To apply the sampling bound, exclude earlier
sources and control the binomial sum for retained blocks, we require
\begin{equation}\label{eq:size}
  \begin{gathered}
    n\ge2da_0,\quad n>k\ell\max(\{0\}\cup\{n_j:j<i\}),\\
    w\ge d,\quad w+1\ge12td,\quad h>4 Z_g,\quad
    n^{d-1}\ge 2\tau d^d .
  \end{gathered}
\end{equation}
The first term of~\eqref{eq:sample} is at most \(2^{-n}\) by
\eqref{eq:choose-t} and \(e>2\). Since \(e<3\), the second is at most
\(n4^{-(w+1)}=1/(4n)\), while the third is less than \(1/4\). The sum is
less than \(1/2\) for \(n\ge16\).

To bound the lower-order terms we use \(E_0\) for the cost of pruning
and ordering the sample, \(E_1\) for the linear term in the description
of a current output and \(E_2\) for the correction list, where
\[
  \begin{aligned}
    E_0&=d+t(1+\lambda(d^d t)),\\
    E_1&=c(2+dt)+3\tau+1,\\
    E_2&=2b A k^2 (L+1)^2(3+2\lambda(k)).
  \end{aligned}
\]
In addition to~\eqref{eq:size} we require
\begin{equation}\label{eq:errors}
  \begin{aligned}
    E_2 w^{2L+1}&\le 2^w,\\
    ((d-1)\rho-1)w&>E_0+E_1+2,\\
    ((d-1)t-C)w&>E_0+C+2.
  \end{aligned}
\end{equation}
The last two conditions hold for all sufficiently large \(w\) by the
positive gaps in~\eqref{eq:choose-t}. For the first we may restrict to
\(w=2^j\). The difference
\(2^j-(2L+1)j\) tends to infinity, since its successive increments
\(2^j-(2L+1)\) are eventually at least one. All thresholds
in~\eqref{eq:size} are fixed, so an integer search terminates.

For the lower bound, \(D\ge(n/d)^d\) since each factor
\((n-j)/(d-j)\) is at least \(n/d\). Substituting this,
\(\binom{tn}h\le2^{tn}\) and \(m!\le(tn)^m\) into~\eqref{eq:pruned} yields
\begin{equation}\label{eq:lower}
  \begin{aligned}
    \log_2 N_*
    &\ge -1-tn+(tn-h)\big((d-1)w-\log_2(d^d t)\big)\\
    &\ge (d-1)t n w-E_0 n.
  \end{aligned}
\end{equation}
Here \(hw\le n\) because \(w\le2^{w/2}\) for even \(w\ge4\), starting at
equality and doubling the right side every two steps.

For the current sources the retained family has size \(r=\tau n\).
By~\eqref{eq:size}, \(2r\le D\), so consecutive ratios show that the
binomial coefficients are nondecreasing up to \(r\). Using
\eqref{eq:binomial}, \(D\le n^d\), \(r\ge n\) and \(r+1\le2^r\), we get
\[
    \sum_{j=0}^r\binom Dj
    \le(r+1)(eD/r)^r\le 2^{r((d-1)w+3)}.
\]
For the correction list each of the \(J\) positions has at most
\(1+k^2n^2\) possibilities, including the blank. Since \(B_L\le(L+1)w^L\),
the logarithm of the number of possible lists is at most
\[
    J(1+2w+2\lambda(k))\le E_2 w^{2L+1}\le n.
\]
Together with \(n!\le2^{nw}\) and \(1+n+dm\le(2+dt)n\), this gives
\begin{equation}\label{eq:upper}
    \log_2 F(n,m,z)\le(1+(d-1)\tau)n w+E_1 n.
\end{equation}

The differences between the lower bound in~\eqref{eq:lower} and the two
upper bounds in~\eqref{eq:upper} and \(Cn(w+1)\), divided by \(n\), are
\[
    ((d-1)\rho-1)w-E_0-E_1
    \qquad\text{and}\qquad
    ((d-1)t-C)w-E_0-C .
\]
Both exceed \(2\) by~\eqref{eq:errors}. Each upper count is thus less than
\(2^{-2n}N_*\), and since \(2\cdot2^{-2n}<1\), their sum satisfies
\begin{equation}\label{eq:strict}
    N_*>F(n,m,z)+2^{C n\log_2(2n)} .
\end{equation}

\section{Restricted prediction rules}\label{app:positive}

The positive results at height two allow a decoder to inspect adjacency
between different representatives. A more restrictive proposal predicts
an edge by the existence of a \emph{common} label. We recall from
\cite[Section~8]{PW} an obstruction to this proposal even for graphs that
admit a reversible sparse encoding. It is independent of the separation in
Theorem~\ref{thm:main}.

We call the two parts of a bipartite graph rows and columns. In each
round the labels are copies of input vertices, at most \(k\) per vertex.
Two FO tests with unary marks give incidence with labels for rows and
columns respectively. Each incidence graph must exclude \(K_{b,b}\).
A label predicts a rectangle consisting of all pairs of a row and a
column incident with it. The round predicts the union of these rectangles.
The residual is the exclusive or of the input relation and all the round
predictions.

\begin{proposition}\label{prop:labels}
There exists a class of bipartite graphs of height two admitting a reversible sparse encoding
for which no fixed finite sequence of such rounds, with fixed \(k,b\), always leaves a
residual of height at most one.
\end{proposition}

\begin{proof}
The obstruction comes from a bipartite base whose degree grows while
four-cycles remain forbidden. We use large girth so that the sparse
encodings also have the stability property of Section~\ref{sec:stable}.

For each \(d\ge3\) a finite \(d\)-regular bipartite graph of girth greater
than \(d+6\) can be obtained from words of length at most \(d+6\) on \(d\)
letters with no consecutive repeats, including the empty word. Each
letter defines an involution pairing a word not ending in that letter
with its extension by the letter whenever there is room, and fixing
unpaired words.
In the product of their permutation group with the two-element group,
let the generators be the involutions paired with the nonidentity bit.
On the subgroup they generate, right multiplication by the generators
defines the edges. The bit gives a bipartition and the generators are
distinct involutions. A nonempty reduced product of length at most \(d+6\)
moves the empty word, since each successive letter extends the word.
Such a product cannot close a simple cycle.

Replacing each base vertex by \(d\) independent twins and each base edge
by all corresponding cross edges gives a graph of height exactly two.
A three-edge path in the base gives a two-ladder, while a three-ladder
would use distinct base rows and distinct base columns and thus give a
base four-cycle. Equal open neighborhoods identify the twin fibers by
regularity and four-cycle exclusion. A reversible encoding retains one
marked representative per fiber, joins representatives according to the
base and attaches the remaining twins as leaves at their representative.
With these marks restored, each representative owns itself and each leaf
has its unique neighbor as owner. Original adjacency is exactly adjacency
of the owners. The encodings have girth tending to infinity, so the tree
argument of Section~\ref{sec:stable} applies to their fixed FO images.

Suppose \(r\) fixed rounds suffice to leave a residual of height at most
one. All the marks pull back to one finite vector per original vertex as
in Section~\ref{sec:copy}. With \(c\) possible vectors and \(d\ge2bc\),
each fiber contains a set of at least \(2b\) vertices with an identical
vector. Arbitrary permutations within this set preserve the marked graph.
Selecting one vertex in each such set gives a copy of the base.

In a given round a selected vertex meets at most \(b-1\) labels based
outside its equal-vector set, since permutations of the set fix all
such labels and make every member incident with them. Nor can it meet
a label based at a different member of the set. Symmetry would give
all ordered distinct pairs for that tag, so two disjoint \(b\)-sets
would give a forbidden incidence biclique. Including at most \(k\)
labels based at the vertex itself, each selected vertex on either side
meets at most \(b-1+k\) labels per round.

At height at most one, two intersecting row neighborhoods coincide,
since a common column and a column in the difference give a two-ladder.
The residual therefore consists of complete bipartite blocks and isolated
vertices, and one label per nontrivial block suffices. Tagging labels by
round, with a separate tag for the residual, makes the base edge bit a
function of the intersection of two label sets of size at most
\(m=r(b-1+k)+1\) each.

The base has growing average degree. To obtain a contradiction, we
show that every four-cycle-free bipartite graph with such a representation
satisfies
\[
    |E|\le 3^{2m}|V|.
\]
We color each label independently left, right or shared with
equal probabilities. We retain the left vertices avoiding right labels
and the right vertices avoiding left labels. Grouping the retained vertices
by their exact subset of shared labels makes every cross intersection
within a group equal to that subset. Hence each group induces an empty
or complete bipartite graph. In the latter case one side has size at most
one by four-cycle exclusion, so at most \(|V|\) edges lie within groups
altogether.

For a given edge, its ends survive in the same group if all common
labels are colored shared and all labels occurring at just one end
receive that end's color. This prescribes at most \(2m\) colors, so
the edge is counted with probability at least \(3^{-2m}\). Taking
expectations gives \(3^{-2m}|E|\le |V|\). Since the base has
\(|E|=d|V|/2\), choosing \(d\ge2bc\) with \(d>2\cdot3^{2m}\) gives
the contradiction.
\end{proof}

\subsection{Constant predictions and unions of forests}

Two further examples indicate why simplifying each round separately can
be misleading. In four successive layers \(x,b,c,y\), join end vertices
when they admit a forward path with one vertex in each layer. A tree with
spine \(x_1,b,c,y_4\) and branches
\[
  \begin{gathered}
    x_1,b_1,c_1,y_1\qquad b,c_2,y_2\qquad c,y_3\\
    b,x_2\qquad c,b_3,x_3\qquad y_4,c_4,b_4,x_4 .
  \end{gathered}
\]
gives the four suffixes of \(y_1,y_2,y_3,y_4\) as the forward neighborhoods.
With an extra row \(x_*\) of empty neighborhood, a constant-zero prediction
leaves this ladder unchanged, while a constant-one prediction gives a new
one on rows \(x_*,x_4,x_3,x_2\) and columns \(y_4,y_3,y_2,y_1\).
This example concerns only constant predictions on the specified positions.

For the union example from \cite[Section~8, \emph{Joint sparsity}]{PW},
let \(m^2\) cells be leaves of row stars and of column stars with distinct
sets of hubs. The two families separately form forests, while their union
is the one-subdivision of \(K_{m,m}\). It is four-cycle-free and hence
these unions form a weakly sparse class. Yet each row hub with its cells,
together with the singleton column hubs, gives a depth-one \(K_{m,m}\)
model. Adding column hub \(i\) to row set \(i\) via its diagonal cell
gives disjoint sets of radius at most two. Cell \((i,j)\) links sets
\(i\) and \(j\) for \(i\ne j\). These unbounded depth-two clique minors
rule out nowhere denseness and bounded expansion. In Lemma~\ref{lem:forest}
acyclicity was required of the entire induced union, including edges
between balls.

\section{Finite checks}\label{app:finite}

The accompanying Python program \texttt{verify.py} tests finite instances
of the arguments. For locality it compares atomic one-point extensions
using the packing tests. For copying it compares two successive operations
with their pullback to named slots. It also tests marked crossings, omitted
paths, reconstruction along retained paths, and the examples of
Appendix~\ref{app:records}. The outward transport tests represent large
finite trees by sharing identical subtrees, including the parent direction
when computing rooted neighborhoods.

For the preimage count in Section~\ref{sec:sample}, the program
enumerates three sampled triples on eight points, allowing one deletion
after counting four- and six-cycles. Separate arithmetic tests compare
the pruned lower bound with the two larger upper bounds of
Appendix~\ref{app:counts} and check the parameter inequalities on sample
values. These tests neither enumerate arbitrary formulas nor construct
the infinite sequence of Section~\ref{sec:diagonal}.

The height test examines all \(1{,}024\) induced subgraphs in
Figure~\ref{fig:blocks} and their reflexive decoding. Exactly \(7^2=49\)
retain the central block and a nonempty set of private points on each side.
Disjoint row and column tests find a three-ladder in precisely these \(49\),
and the other \(975\) pass the copying-free decoding test of
Proposition~\ref{prop:lower}. None of the induced subgraphs has a four-ladder
or a co-matching of order three. Further tests cover the mixed neighborhoods of
Lemma~\ref{lem:nearcomplete} and the star encoding for both component kinds
in Theorem~\ref{thm:two}.

For Appendix~\ref{app:positive} the program checks a cubic base of girth
ten, the three-edge path obstruction with one label per vertex, all \(729\)
three-colorings of the six-cycle edge labels, the two constant predictions
and the depth-one \(K_{9,9}\) model. The arguments in the text establish
the assertions over all rules and sources.

\section*{Formalization}

The accompanying Lean~4 library proves all 17 numbered results, from
Theorem~\ref{thm:main} through Proposition~\ref{prop:labels}. The proofs
differ in some constructions and in the choice of witnesses. For
Lemmas~\ref{lem:forest} and~\ref{lem:effective}, the formal proof
decomposes the selected labels along the forest and constructs their
matrix of local pair types by successive binary joins.

For Theorem~\ref{thm:main} the library counts families of exactly
\(m-z\) retained blocks using the degree-independent bound in the proof
of Lemma~\ref{lem:decode}. It uses the same factorial cancellation as
Section~\ref{sec:diagonal} with different sampling parameters. The search
returns the first code passing its finite tests, so the resulting sequence
may differ from the one chosen here. The logarithmic degree bound in
Lemma~\ref{lem:prune} is proved separately for the pruned candidates
and is not asserted for that computed sequence.

For Theorem~\ref{thm:two} the formal proof uses eight anchors in each
component of the representative graph containing a \(K_{4,4}\), without
requiring the full component classification above. For
Proposition~\ref{prop:labels} it uses integer point--line incidences in
place of the regular bases. The Lean proofs are independent of the
finite checks in \texttt{verify.py}.

\section*{Author contributions and AI disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}